\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Pj}{\mathbb{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\N}{\operatorname{N}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\lcm}{\operatorname{lcm}}

\title{A Deterministic Polynomial-time Algorithm for the Discrete\\
Logarithm Problem in Finite Fields of Fixed Characteristic}
\author{ Shuchang Liu, Bingsheng Zhang\footnote{Corresponding author: bingsheng@zju.edu.cn}, and Kui Ren \\
The State Key Laboratory of Blockchain and Data Security, Zhejiang University
}

\date{16 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Classical algorithms for the discrete logarithm problem in finite fields $\F_{p^n}^\times$ of odd prime characteristic $p \ge 3$ previously required superpolynomial time, achieving sub-quasi-polynomial expected time in the Las Vegas model and subexponential time $L_{p^n}[1/2, O(1)]$ in the deterministic model. While Zhang recently gave a deterministic polynomial-time algorithm for binary fields $\F_{2^n}^\times$, the case of odd characteristics $p \ge 3$ remained open.

In this paper, we construct an unconditional uniform deterministic multitape Turing machine that solves the discrete logarithm problem $g^x = h$ in $\F_{p^n}^\times$ for every odd prime $p \ge 3$ and extension degree $n \ge 1$ in worst-case time $\widetilde{O}(p^{12} n^{14})$ and working space $\widetilde{O}(p^8 n^9)$, simplifying to time $\widetilde{O}(p^{12} n^2)$ when $p \ge 96n + 40$. Combined with the binary-field case, this places discrete logarithms in $\F_{p^n}^\times$ in the deterministic complexity class $\mathsf{P}$ for every fixed prime $p \ge 2$. The algorithm uses zero random bits, assumes no unproven number-theoretic hypotheses, and requires neither a supplied primitive root nor the factorization of $p^n - 1$. For growing characteristics $Q = p^n$, its running time is asymptotically smaller than heuristic randomized $L_Q[1/3, c]$ number-field-sieve bounds whenever $\log p = o(\sqrt{n}\log n)$. Our proof extends elliptic-quartic relation collection to odd characteristic via three technical ingredients: (i) Hasse-shifted Kummer interpolation with Frobenius-graph root-multiplicity bounds in place of Artin--Schreier linearity, (ii) one-step ascension on the $2$-isogeny volcano with dual-isogeny pullback to resolve the $2$-Sylow twist-parity obstruction when $4 \mid n$, and (iii) a quadratic-discriminant secant invariant in place of characteristic-two eigenline counting.
\end{abstract}

\pagebreak

\tableofcontents

\pagebreak
\section{Introduction}\label{sec:intro}

Let $p$ be a prime and let $n \ge 1$ be an integer. An explicit presentation of the finite field $\F_{p^n}$ of cardinality $Q = p^n$ is given by a monic irreducible polynomial $f \in \F_p[T]$ of degree $n$, so that elements of $F = \F_p[T]/(f)$ are represented in the power basis $\{1, T, \dots, T^{n-1}\}$ using $\Theta(n \log p)$ bits. Given two nonzero elements $g, h \in F^\times$, the discrete logarithm problem asks whether $h$ lies in the cyclic subgroup $\langle g \rangle \subseteq F^\times$ and, whenever it does, asks for the least nonnegative integer $x$ satisfying $g^x = h$. Alongside integer factorization, determining the asymptotic complexity of finite-field discrete logarithms across the small, medium, and large characteristic regimes is a central problem of algorithmic number theory and public-key cryptography.

\subsection{Prior Research on Finite-Field Discrete Logarithms}\label{sec:prior}

Algorithms for the discrete logarithm problem in $\F_{p^n}^\times$ divide sharply according to how the characteristic $p$ scales relative to the extension degree $n$. Write
\[
  L_Q[\alpha, c] = \exp\Bigl((c + o(1))(\log Q)^\alpha (\log\log Q)^{1-\alpha}\Bigr)
\]
for subexponential complexity scales in $Q = p^n$. Table~\ref{tab:dlp-landscape} summarizes prior rigorous, heuristic, randomized, and deterministic bounds across these regimes.

\paragraph{Generic and subexponential index-calculus methods.}
In any cyclic group of known factored order $M = \prod_i \ell_i^{e_i}$, combining Pohlig--Hellman reduction \cite{PohligHellman78} with Shanks's baby-step giant-step method \cite{Shanks71} computes discrete logarithms deterministically in $\widetilde{O}(\sum_i e_i \sqrt{\ell_i})$ group operations, matching the generic lower bounds of Nechaev \cite{Nechaev94} and Shoup \cite{Shoup97}. Exploiting polynomial and integer representations in finite fields bypasses generic lower bounds via index calculus \cite{Adleman79}. Pomerance \cite{Pomerance87} established a rigorous randomized $L_Q[1/2, O(1)]$ bound for prime fields, while Gordon \cite{Gordon93}, Joux, Lercier, Smart, and Vercauteren \cite{JLSV06}, and Barbulescu and Pierrot \cite{BP14} developed the Number Field Sieve and its medium-prime and multiple-field variants to reach heuristic randomized $L_Q[1/3, c]$ complexity across medium and large characteristics.

\paragraph{Quasi-polynomial and sub-quasi-polynomial descent in small characteristic.}
For small characteristic, the function-field algebraic geometry of Frobenius actions yields dramatically faster randomized algorithms. Building on Frobenius-representation models, Barbulescu, Gaudry, Joux, and Thom\'e \cite{BGJT14} proposed a heuristic quasi-polynomial descent running in time $(pn)^{O(\log n)}$. Eliminating the unproved existence of polynomial Frobenius models, Kleinjung and Wesolowski \cite{KW22} introduced $(q, n)$-elliptic curve models over auxiliary extensions of logarithmic degree and proved an unconditional randomized expected time bound of $(pn)^{2\log_2 n + O(1)}$; see also Lido \cite{Lido25}. More recently, Cogentic \cite{Cogentic26} improved the randomized complexity for fixed characteristic $p$ to sub-quasi-polynomial expected time $\exp\bigl((2 + o(1))(\log n)^2 / \log\log\log n\bigr)$. Every descent step in these algorithms relies on random sampling of splitting polynomials over $\mathrm{PGL}_m$-orbits to avoid algebraic traps.

\paragraph{Deterministic algorithms in finite fields.}
In the deterministic model without unproven number-theoretic hypotheses or random bits, progress beyond exponential square-root search occurred only very recently. For general finite fields of bit length $B = \lceil \log_2 Q \rceil$, deterministic subexponential algorithms running in polynomial space were obtained by Sulmone \cite{Sulmone26} in time $2^{O(B/\sqrt{\log B})}$ and by Zhang \cite{ZhangGauss26} via lattice Gaussian sums in time $L_Q[1/2, 2\sqrt{6}]$. In December 2026, Zhang \cite{ZhangBinary26} proved that discrete logarithms in binary fields $\F_{2^n}^\times$ can be computed in deterministic polynomial time $\widetilde{O}(n^{14})$ and working space $\widetilde{O}(n^9)$ by combining bidegree-$(2,2)$ elliptic-quartic circle equations with two-round Artin--Schreier interpolation. Whether deterministic polynomial time extends beyond characteristic two to odd prime characteristics $p \ge 3$, where Artin--Schreier linearity fails, quadratic twists encounter $2$-Sylow parity obstructions at $4 \mid n$, and characteristic-two secant identities break down, remained open.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Algorithm & Field Regime & Model & Time Complexity & Key Premise / Notes \\
\midrule
Shanks \cite{Shanks71} & Generic $\F_Q^\times$ & Det. & $Q^{1/2+o(1)}$ & Unconditional, $Q^{1/2+o(1)}$ space \\
JLSV / MNFS \cite{JLSV06,BP14} & Med./Large $p$ & Heur.\ Rand. & $L_Q[1/3, c]$ & Smoothness heuristics \\
BGJT \cite{BGJT14} & Small char.\ $p$ & Heur.\ Rand. & $(pn)^{O(\log n)}$ & Heuristic Frobenius model \\
KW \cite{KW22} & Arbitrary $p, n$ & Las Vegas & $(pn)^{2\log_2 n + O(1)}$ & Rigorous elliptic presentation \\
Cogentic \cite{Cogentic26} & Fixed char.\ $p$ & Las Vegas & $\exp\bigl(\frac{(2+o(1))\log^2 n}{\log\log\log n}\bigr)$ & Randomized descent \\
Sulmone \cite{Sulmone26} & General $\F_Q^\times$ & Det. & $2^{O(B/\sqrt{\log B})}$ & Poly space ($B = \lceil \log_2 Q\rceil$) \\
Zhang \cite{ZhangGauss26} & General $\F_Q^\times$ & Det. & $L_Q[1/2, 2\sqrt{6}]$ & Lattice Gaussian sums, poly space \\
Zhang \cite{ZhangBinary26} & Binary $\F_{2^n}^\times$ & Det. & $\widetilde{O}(n^{14})$ & Characteristic $p = 2$ only \\
\textbf{Theorem~\ref{thm:main}} & \textbf{All odd $p \ge 3$} & \textbf{Det.} & $\widetilde{O}(p^{12} n^{14})$ & \textbf{Unconditional, $\widetilde{O}(p^8 n^9)$ space} \\
\textbf{Corollary~\ref{cor:fixed}} & \textbf{Every fixed $p \ge 2$} & \textbf{Det.} & $\widetilde{O}(n^{14})$ & \textbf{Complete fixed-$p$ classification} \\
\bottomrule
\end{tabular}
\caption{Comparison of classical discrete logarithm algorithms in finite fields $\F_Q^\times$ with $Q = p^n$.}\label{tab:dlp-landscape}
\end{table}

\subsection{Our Results}\label{sec:results}

In this paper, we resolve the fixed-characteristic discrete logarithm problem in full generality by constructing an unconditional deterministic algorithm whose running time is polynomial in both $p$ and $n$. Throughout this work, bit operations and working space are measured on a fixed deterministic multitape Turing machine, and $\widetilde{O}(\cdot)$ suppresses fixed powers of $\log(2 + pn)$.

\begin{theorem}[Main Theorem in Odd Characteristic]\label{thm:main}
Let $p \ge 3$ be an odd prime, let $n \ge 1$ be an integer, and let $f \in \F_p[T]$ be a monic irreducible polynomial of degree $n$. Put $F = \F_p[T]/(f)$. Given $p$, the coefficients of $f$, and two nonzero elements $g, h \in F^\times$ in the power basis, a uniform deterministic classical algorithm computes $m_g = \ord(g)$ and outputs either the least nonnegative integer $x < m_g$ satisfying $g^x = h$, or the failure symbol $\bot$ when no such integer exists, certified by $g^{m_g} = 1 \ne h^{m_g}$. The algorithm performs $\widetilde{O}(p^{12} n^{14})$ bit operations and uses $\widetilde{O}(p^8 n^9)$ bits of working space. Whenever $p \ge 96n + 40$, its running time is $\widetilde{O}(p^{12} n^2)$ bit operations. No primitive root, group order factorization, advice string, or randomness is required.
\end{theorem}

Combining Theorem~\ref{thm:main} for all odd primes $p \ge 3$ with the binary-field theorem of Zhang \cite{ZhangBinary26} for $p = 2$ yields a complete deterministic polynomial-time theorem across every fixed prime characteristic.

\begin{corollary}[All Fixed Prime Characteristics Lie in $\mathsf{P}$]\label{cor:fixed}
For every fixed prime $p \ge 2$, the discrete logarithm problem in $\F_{p^n}^\times$ presented by an arbitrary monic irreducible degree-$n$ modulus over $\F_p$ is solvable in deterministic time $\widetilde{O}(n^{14})$ and deterministic space $\widetilde{O}(n^9)$. In particular, the fixed-characteristic discrete logarithm problem belongs to $\mathsf{P}$ for every prime characteristic.
\end{corollary}

Since the complexity bound $\widetilde{O}(p^{12} n^{14})$ of Theorem~\ref{thm:main} holds uniformly in both $p$ and $n$, it remains polynomial whenever $p \le n^C$ for a constant $C > 0$, and remains subexponential well into the growing-characteristic regime. Our third result determines the exact asymptotic threshold at which Theorem~\ref{thm:main} improves upon heuristic $L_Q[1/3, c]$ medium-prime number-field-sieve complexity scales.

\begin{theorem}[{Sharp Crossover Against $L_Q[1/3, c]$ Envelopes}]\label{thm:crossover}
Let $p = p(n) \ge 3$ be a sequence of odd primes, put $Q = p^n$, and let $\mathcal{E}(p, n) = p^{12} n^{14} (\log(2 + pn))^D$ with $D \ge 0$ denote the deterministic bit-operation envelope of Theorem~\ref{thm:main}. Write $\Phi(Q) = (\log Q)^{1/3} (\log\log Q)^{2/3}$. As $n \to \infty$, the following assertions hold:
\begin{enumerate}[label=(\roman*)]
\item We have $\log \mathcal{E}(p, n) = o(\Phi(Q))$ if and only if $\log p = o(\sqrt{n}\log n)$.
\item If $\log p \sim \kappa \sqrt{n}\log n$ for a constant $\kappa > 0$, then
\[
  \frac{\log \mathcal{E}(p, n)}{\Phi(Q)} \longrightarrow 12\,\kappa^{2/3}\left(\frac{2}{3}\right)^{2/3},
\]
which is strictly smaller than $c$ whenever $\kappa < \frac{3}{2}(c/12)^{3/2}$.
\item At the $L_Q[1/3]$ boundary $p = L_Q[1/3, c']$ with $c' > 0$, one has $\log p \sim \frac{3}{2}(c')^{3/2}\sqrt{n}\log n$ and
\[
  \frac{\log \mathcal{E}(p, n)}{\Phi(Q)} \longrightarrow 12 c',
\]
which strictly improves upon $L_Q[1/3, c]$ whenever $12 c' < c$.
\end{enumerate}
\end{theorem}

For the Medium-Prime Number Field Sieve with $c = (96/9)^{1/3} \approx 2.20128$ \cite{JLSV06}, Theorem~\ref{thm:crossover} shows that our unconditional deterministic algorithm has strictly smaller asymptotic complexity throughout $\log p = o(\sqrt{n}\log n)$ and up to $p = L_Q[1/3, c']$ for every $c' < (96/9)^{1/3}/12 \approx 0.18344$.

\subsection{Technical Overview}\label{sec:overview}

To explain the algebraic difficulties that separate odd prime characteristics $p \ge 3$ from characteristic two, we first outline the two-stage architecture common to elliptic-quartic discrete logarithm algorithms and then detail how we overcome each odd-characteristic obstruction.

\paragraph{Two-stage architecture over an auxiliary square field.}
Given $g, h \in F^\times$ of multiplicative group size $M = p^n - 1$, one chooses a small even multiple $d > 3$ of $n$ and a square prime power $q = s^2$ with $s = p^e$, and removes all prime-power divisors of $M$ at primes $\ell \le 2q$ by trial division. This factors $M = S_0 L$, where $S_0$ is $2q$-smooth and every prime divisor of the unfactored cofactor $L$ exceeds $2q$. Prime-power factors dividing $S_0$ are solved directly by digit-by-digit Pohlig--Hellman in time polynomial in $q$ and $n \log p$.

When $L > 1$, one constructs over $k = \F_q$ an ordinary elliptic curve $E : y^2 = f_E(x)$ containing a rational point $Q \in E(k)$ of order $d$, together with the quotient isogeny $\varphi : E \to E_1 = E/\langle Q \rangle$. By Lang's theorem, solving $\pi_q(P) - P = Q$ produces a geometric point $P = (\alpha, \beta) \in E(\F_{q^d})$ whose $x$-coordinate generates $J = \F_{q^d} = k(\alpha)$, into which $F$ embeds via $n \mid d$. In the first stage, plane sections of a bidegree-$(2,2)$ Segre elliptic quartic model of the quadratic twist $X = E_1^{\mathrm{tw}}$ assemble a sparse homogeneous linear system over the ring $R = \Z/L\Z$ without factoring $L$. Projecting a rank-one generator of its kernel onto the odd-order doubled twist subgroup $T_0 = 2 X(k)$ determines the discrete logarithms of ratios $(\alpha - z)/(\alpha - z_0)$ modulo $L$ up to a single common unit $\kappa \in R^\times$. In the second stage, raising each input $w \in \{g, h\}$ to $S_0$ times these scaled table entries converts the field norm $\N_{J/F}$ into an evaluation table $R_w(z) = \lambda_w q_0(z)^{X_w}$ over $J$, where $X_w = ((q^d - 1)/L) x_w < q^d - 1$. Recovering $X_g$ and $X_h$ by two rounds of polynomial interpolation over $J$ cancels the unknown unit $\kappa$ via the linear congruence $x_g x \equiv x_h \pmod{L}$.

\paragraph{Obstruction 1: Kummer cluster overlap and two independent multiplicity proofs.}
In characteristic two, the horizontal coordinates of a quadratic twist $E^{\mathrm{tw}}(k)$ are cut out by an Artin--Schreier trace condition $\Tr_{k/\F_2}(z + c/z) = 1$. The resulting polynomial indicator modulo $T^q - T$ is sparse and automatically isolates a clean monomial window of width $q/8$. In odd characteristic $p \ge 3$, horizontal coordinates of the quadratic twist of $y^2 = f_E(x)$ away from $2$-torsion are cut out instead by the Legendre nonresidue condition
\[
  \chi_f(z) = f_E(z)^{(q-1)/2} = -1, \qquad \Omega = \{z \in k : \chi_f(z) = -1\}.
\]
The exact polynomial indicator of $\Omega$ on $k$ is proportional to $U(T) - V(T^s)$, where $U(T) = f_E(T)^{(s+1)/2}$ and $V(Y) = f_E^{(s)}(Y)^{(s+1)/2}$. Two immediate obstructions appear when we attempt to bound the $s$-adic root multiplicity $[\ord_\xi W]_s$ of nonzero polynomials satisfying $W(z) = G(z^s)$ on $\Omega$:
\begin{enumerate}[label=(\roman*)]
\item \emph{Genuine failure at cubic branch points:} Taking $W(T) = U(T)$ and $G(Y) = -V(Y)$ gives $W(z) = G(z^s)$ at every $z \in \Omega$, yet $\ord_\rho W = (s+1)/2$ grows linearly with $s$ at each root $\rho$ of $f_E$. Any valid odd-characteristic multiplicity theorem must therefore exclude the branch locus $f_E(\xi) = 0$ and ensure that all interpolation roots lie outside it. In our construction, every target root has degree at least $d \ge 4$ over $k$, whereas roots of $f_E$ have degree at most $3$.
\item \emph{Subleading cluster collision for $p \ge 11$:} Writing $(s+1)/2 = a + \frac{p-1}{2}\frac{s}{p}$ with $a = (s/p + 1)/2$ expands $V(T^s)$ into $\frac{3(p-1)}{2} + 1$ monomial clusters spaced by $q/p$:
\[
  V(T^s) = \bigl(f_E^{(s)}(T^s)\bigr)^a \sum_{m=0}^{3(p-1)/2} c_m^{q/p} T^{m q/p}.
\]
When $p \ge 11$, terms from clusters $m \ge p$ wrap modulo $T^q - T$ down to $\frac{1}{2}q + O(s)$, while the subleading $(p-2)$-nd cluster sits right below $\frac{p-1}{p}q$ and leaves no $\Theta(q)$ gap on generic unshifted Weierstrass models where $c_{p-2} \ne 0$.
\end{enumerate}

In Section~\ref{sec:kummer}, we establish the required Kummer root-multiplicity bound by two self-contained routes. Our first route is purely algebraic and one-dimensional. Expanding $f_E(Z + \tau)^{(p-1)/2} = \sum_{j=0}^{3(p-1)/2} c_j(\tau) Z^j$, we observe that every index $j \ge p$ in this sum has base-$p$ form $p + j_0$ with $j_0 \le (p-3)/2 < p - 2$. By Lucas's theorem, $\binom{j}{p-1} \equiv \binom{j}{p-2} \equiv 0 \pmod{p}$ for all $j \ge p$. Thus $c_{p-1}(\tau) = H_p(E) \in k^\times$ is the translation-invariant Hasse invariant of $E$, while
\[
  c_{p-2}(\tau) = c_{p-2}(0) - H_p(E)\tau
\]
is strictly linear in $\tau$. Translating by $\tau_* = c_{p-2}(0)/H_p(E)$ annihilates the entire $(p-2)$-nd cluster and opens an unconditional gap of width $\frac{q}{2p} - O(s)$ below $T^{\frac{p-1}{p}q}$, even when $f_E(\tau_*) = 0$. Combining a truncated power-series inverse of the envelope $(f^{(s)}(T^s))^a$ with a local residue-window Toeplitz projection places $W$ inside $U \cA_\ell + \cA_\ell$, where degree parity of the local Kummer norm $Q(T)^2 - f(\xi)^s f(T) P(T)^2$ bounds $[\ord_\xi W]_s \le 2\Delta_0 + 5$ at field size $q = O(p^4 n^2)$.

Our second route adapts the two-Frobenius-graph surface method on $C \times C^{(s)}$ to odd characteristic by multiplying both graph sections by the defining cubic, prescribing $f_E(z) W(z)$ on $\Gamma_u$ and $f_E^{(s)}(z')^s G(z')$ on $\Gamma_v$. These cubic multipliers force both sections to vanish and agree at the $2$-torsion branch points in $\Gamma_u \cap \Gamma_v$, while shifting the bundle parameter $b \in \{\Delta_0 + 4, \Delta_0 + 5\}$ by at most $1$ makes the finite pullback degree $a^2 = (s + 1 - 2b)^2$ invertible in characteristic $p$ so normalized trace splits cohomology. This removes the extra factor of $p$ from $s$, shrinking $q$ from $O(p^4 n^2)$ to $O(p^2 n^2)$ and allowing $q = p^2$ whenever $p \ge 8\Delta_0 + 40$.

\paragraph{Obstruction 2: The $2$-Sylow twist parity barrier when $4 \mid n$.}
In characteristic two, $q = 2^{2e}$ gives $2(q + 1) \equiv 2 \pmod{4}$, so choosing $4d \mid m = \#E(k)$ always gives twist cardinality $|T_1| = 2(q + 1) - m \equiv 2 \pmod{4}$. Then $T_1 = X(k)$ has a unique $2$-torsion point $b$, the doubled subgroup $T_0 = 2T_1$ has odd order $|T_1|/2$, and $\varphi(E^{\mathrm{tw}}(k)) = T_0$ covers the entire twist sample set.

In odd characteristic, every odd square satisfies $q = s^2 \equiv 1 \pmod{8}$, which forces
\[
  2(q + 1) \equiv 4 \pmod{8}.
\]
When $4 \nmid n$, our degree choice gives $2 \parallel d$, allowing an odd multiple $m = \mu d \equiv 2 \pmod{4}$ for which $|T_1| = 2(q + 1) - m \equiv 2 \pmod{4}$ retains full-twist coverage. When $4 \mid n$, however, $n \mid d \mid m$ forces $4 \mid m$ and hence $|T_1| \equiv 4 \pmod{8}$ whenever $8 \mid m$ (whereas $m \equiv 4 \pmod{8}$ makes $|T_1|$ divisible by $8$). Worse still, if $T_1$ had cyclic $2$-Sylow subgroup $\Z/4\Z$, then $T_0 = 2T_1$ would have even order and doubling on $T_0$ would fail to be bijective; even when $T_1[2] \cong (\Z/2\Z)^2$, the odd-order subgroup $T_0 = 2T_1$ has index $4$ in $T_1$, so $\varphi^{-1}(T_0) \cap E^{\mathrm{tw}}(k) = 2 E^{\mathrm{tw}}(k)$ yields scaled logarithms only on the $2$-descent half-set $\Omega_+ = x(2T \setminus \{O, Z_0\})$.

We resolve the $4 \mid n$ case unconditionally in Section~\ref{sec:curves} via two geometric steps on the $2$-isogeny volcano:
\begin{enumerate}[label=(\arabic*)]
\item We choose $8d \mid m$ and select a cyclic curve $E/k$ of order $m$ on the volcano floor at $2$, so $\#E[2](k) = 2$ with unique rational $2$-torsion point $Z_0$. Localizing the endomorphism lattice at the prime $2$, we prove that quotienting $E$ by \emph{any} rational cyclic subgroup $C \subseteq E(k)$ of even order dividing $m/2$ automatically adjoins $(\pi' - 1)/2$ to $\End(E/C)$. Applying this ascension lemma to $C = \langle Q \rangle$ splits $X[2](k) \cong (\Z/2\Z)^2$, ensuring $X(k) \cong (\Z/2\Z)^2 \times T_0$ with $|T_0|$ odd and $b \notin T_0$.
\item Instead of interpolating directly on the half-set $\Omega_+$, we pass to the $2$-isogenous curve $\widetilde{E} = E/\langle Z_0 \rangle$ and its dual $2$-isogeny $\hat{\psi}_0 : \widetilde{E} \to E$. Applying the same volcano ascension lemma to $C = \langle Z_0 \rangle$ gives $\#\widetilde{E}^{\mathrm{tw}}[2](k) = 4$, so $\hat{\psi}_0$ maps $\widetilde{E}^{\mathrm{tw}}(k)$ onto the unique index-$2$ subgroup $2T$ of $T \cong (\Z/4\Z) \times T_{\mathrm{odd}}$ and sends the full cubic nonresidue locus $\widetilde{\Omega}$ of $\widetilde{E}$ two-to-one onto $\Omega_+$ via $z(\tilde{t}) = P_2(\tilde{t})/(\tilde{t} - \tilde{t}_0)$. Since $\gcd(L, q - 1) = 1$, we have $(q - 1) \mid ((q^d - 1)/L)$, so the rational denominator $(\tilde{t} - \tilde{t}_0) \in k^\times$ vanishes identically upon exponentiation to $X_w$, converting $(\alpha - z(\tilde{t}))^{X_w}$ into a constant multiple of $Q_0(\tilde{t})^{X_w}$ for a separable monic quadratic polynomial $Q_0 \in J[T]$ on a full cubic twist.
\end{enumerate}

\paragraph{Obstruction 3: Secant Gram symmetry via quadratic discriminants.}
To prove that the projected solution space of the quartic circle system over $R = \Z/L\Z$ is free of rank one without factoring $L$, one lifts the boundary-eliminated incidence matrices $M_r$ to $\widehat{R} = \Z/L^2\Z$ and compares $M_r^{\mathsf{T}} W M_{r'}$ against $M_{r'}^{\mathsf{T}} W M_r$. In characteristic two \cite{ZhangBinary26}, this comparison uses $B_0(F, F) = 0$ for the polarized determinant $B_0(F, G') = \det(F + G') - \det F - \det G'$ together with Artin--Schreier root counts. In odd characteristic, $B_0(F, F) = 2\det F \ne 0$. In Section~\ref{sec:quartic}, we replace the Artin--Schreier invariant by the quadratic characteristic discriminant
\[
  \Delta_{\mathrm{quad}}(F, G') = B_0(F, G')^2 - 4\det F \det G' \in k.
\]
Projective proportionality $F \sim G'$ forces $\Delta_{\mathrm{quad}}(F, G') = 0$ with rational repeated eigenvalue $B_0(F, G')/(2\det F) \in k$, producing the exact symmetric weighted inner product $1 + q[F_r(x) \sim F_{r'}(y)] + q[F_{r'}(x) \sim F_r(y)]$ over $\widehat{R}$.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation and Computational Model}\label{sec:notation}

All algorithms are specified uniformly for a standard deterministic multitape Turing machine. Each step charges unit cost for tape-head movements and symbol transitions, and we measure arithmetic operations in standard bit complexity. Logarithms without a base denote natural logarithms in asymptotic $L_Q$-calculations and base-$2$ bit lengths where indicated. For any integer $b > 0$ and $a \in \Z$, we write $[a]_b \in \{0, 1, \dots, b - 1\}$ for the least nonnegative residue of $a$ modulo $b$. For a polynomial $Q(T) = \sum_j u_j T^j$ over a ring of characteristic $p$ and any power $m = p^r$, we write $Q^{(m)}(T) = \sum_j u_j^m T^j$ for coefficientwise Frobenius action. Table~\ref{tab:notation} summarizes our global notation.

\begin{table}[ht]
\centering
\small
\begin{tabular}{p{0.27\textwidth}p{0.67\textwidth}}
\toprule
Symbol & Meaning \\
\midrule
$p$, $n$, $Q = p^n$ & Input odd prime characteristic, extension degree, and field cardinality \\
$f \in \F_p[T]$, $F = \F_p[T]/(f)$ & Monic irreducible degree-$n$ input modulus and power-basis target field \\
$B = \lceil n \log_2 p \rceil$, $M = p^n - 1$ & Bit-length scale of elements of $F$ and multiplicative group order $|F^\times|$ \\
$d$, $r_0 \in \{1, 2\}$, $\Delta_0 = 2 r_0 d$ & Auxiliary fiber degree ($n \mid d$), interpolation factor degree, and degree budget \\
$s = p^e$, $q = s^2$, $k = \F_q$, $k_2 = \F_{q^2}$ & Auxiliary prime power, square field size, base field, and quadratic extension \\
$J = \F_{q^d} = k(\alpha)$, $N = q^d - 1$ & Lang fiber extension field containing $F$ and its multiplicative group size \\
$S_0$, $L$, $R = \Z/L\Z$, $\widehat{R} = \Z/L^2\Z$ & $2q$-smooth part and rough cofactor of $M = S_0 L$, and modular rings \\
$E$, $E_1 = E/\langle Q \rangle$, $X = E_1^{\mathrm{tw}}$ & Floor ordinary curve over $k$, degree-$d$ quotient curve, and twisted quartic curve \\
$T = E^{\mathrm{tw}}(k)$, $T_1 = X(k)$, $T_0 = 2T_1$ & Rational twist point groups and odd-order doubled twist subgroup \\
$\Omega$, $\Omega_+$, $\widetilde{E} = E/\langle Z_0 \rangle$, $\widetilde{\Omega}$ & Cubic nonresidue set, $2$-descent half-set, $2$-isogenous curve, and dual pullback locus \\
$H_p(E)$, $\tau_* \in k$, $\Delta_{\mathrm{quad}}(F, G')$ & Hasse invariant of $E$, subleading-cluster Hasse shift, and secant discriminant \\
\bottomrule
\end{tabular}
\caption{Summary of global notation.}\label{tab:notation}
\end{table}

\subsection{Input Specification, Parameter Schedule, and Extra-Precision Lift}\label{sec:params}

An input instance in characteristic $p$ consists of a degree $n \ge 1$, a monic polynomial $f(T) = T^n + \sum_{i=0}^{n-1} f_i T^i \in \F_p[T]$, and two nonzero polynomials $g(T), h(T) \in \F_p[T]$ of degree strictly less than $n$. A deterministic algorithm must first verify that the input word is well-formed and that $f$ is irreducible over $\F_p$, rejecting malformed or reducible inputs, and on valid inputs must compute the exact multiplicative order $e = \ord_{F^\times}(g)$ together with either the unique integer $x \in [0, e)$ satisfying $g^x \equiv h \pmod{f}$ or the failure marker $\bot$ certifying $h \notin \langle g \rangle$ via $g^e \equiv 1 \not\equiv h^e \pmod{f}$.

Fix an odd prime $p \ge 3$ and an extension degree $n \ge 1$. To unify all extension degrees $n \ge 1$ with $d > 4$ and without small-degree parity exceptions, we set
\begin{equation}\label{eq:params-odd}
  d = \begin{cases}
    6 & \text{if } n \in \{1, 2\},\\
    8 & \text{if } n = 4,\\
    \lcm(2, n) & \text{if } n = 3 \text{ or } n \ge 5,
  \end{cases}
  \qquad
  r_0 = \begin{cases}
    1 & \text{if } 4 \nmid n,\\
    2 & \text{if } 4 \mid n,
  \end{cases}
  \qquad
  \Delta_0 = 2 r_0 d.
\end{equation}
From \eqref{eq:params-odd}, we immediately obtain $6 \le d \le 6n$ (in particular $d > 4$), $n \mid d$, $2 \parallel d$ (meaning $d \equiv 2 \pmod{4}$) whenever $4 \nmid n$, and $4 \mid d$ whenever $4 \mid n$. Let $s = p^e$ with $e \ge 1$ be the least power of $p$ satisfying
\begin{equation}\label{eq:s-bound}
  s \ge 8\Delta_0 + 40,
\end{equation}
and set $q = s^2 = p^{2e}$, $k = \F_q$, $k_i = \F_{q^i}$, $J = \F_{q^d}$, $M = p^n - 1$, and $N = q^d - 1$. Minimality of $e$ gives $s < (8\Delta_0 + 40)p = O(pn)$ and $q = O(p^2 n^2)$. Note that $\Delta_0 \le 12n$ for all $n \ge 1$ (attained at $n = 1$, where $d = 6, r_0 = 1, \Delta_0 = 12$; at $n = 4$, where $d = 8, r_0 = 2, \Delta_0 = 32 = 8n \le 12n$; and for $4 \mid n$ with $n \ge 8$, where $d = n, r_0 = 2, \Delta_0 = 4n$); hence whenever $p \ge 96n + 40 \ge 8\Delta_0 + 40$, we have $e = 1$, $s = p$, and $q = p^2$. Divisibility $n \mid d$ also gives $M = p^n - 1 \mid (p^d - 1) \mid (p^{2ed} - 1) = N$.

By trial division over all primes $\ell \le 2q$, we factor
\begin{equation}\label{eq:smooth-rough}
  M = p^n - 1 = S_0 L,
\end{equation}
where every prime divisor of $S_0$ is at most $2q$, every prime divisor of $L$ strictly exceeds $2q$, and $\gcd(S_0, L) = 1$. Whenever $L = 1$, no elliptic curve or quartic system is needed and the algorithm proceeds directly to Pohlig--Hellman on $S_0$. When $L > 1$, we define the residue rings
\[
  R = \Z/L\Z, \qquad \widehat{R} = \Z/L^2\Z, \qquad u = (s \bmod L) \in R^\times.
\]
Every positive integer at most $2q$ is coprime to $L$ and is therefore invertible in both $R$ and $\widehat{R}$. In particular, $2$, $p$, $d$, $e$, $s$, $q$, $q - 1$, $q + 1$, and every elliptic-curve cardinality over $k$ (bounded by $q + 1 + 2s < 2q$ via Hasse's theorem) belong to $\widehat{R}^\times$. The secant norm calculation in Section~\ref{sec:quartic} requires lifting the $d$-th root of unity $u \in R^\times$ to $\widehat{R}^\times$ while controlling the first-order defect $q - \widehat{u}^2$.

\begin{lemma}[Extra-Precision Hensel Root Modulo $L^2$]\label{lem:extra-odd}
Assume $L > 1$. The element
\begin{equation}\label{eq:uhat-def}
  \widehat{u} = s - \frac{s^d - 1}{d s^{d-1}} \in \widehat{R}
\end{equation}
lifts $u \in R^\times$ to $\widehat{R}^\times$ and satisfies $\widehat{u}^d = 1$ in $\widehat{R}$. In $\widehat{R}$, the difference $q - \widehat{u}^2$ equals $L$ times a unit of $\widehat{R}$, and $q - \widehat{u}^{-2}$ is a unit of $\widehat{R}$.
\end{lemma}

\begin{proof}
Write $d = c_0 n$, so $c_0 = d/n \in \{1, 2, 3, 6\}$ satisfies $1 \le c_0 \le 6 < 2q$. Since $M = S_0 L$ divides $s^d - 1$, let us first check that the integer quotient $(s^d - 1)/L$ is invertible modulo $L$. Expanding $s^d = p^{ed} = (1 + M)^{c_0 e}$ by the binomial theorem gives
\[
  \frac{s^d - 1}{L} = c_0 e S_0 + L S_0^2 \sum_{j=2}^{c_0 e} \binom{c_0 e}{j} M^{j-2} \equiv c_0 e S_0 \pmod{L}.
\]
Each of the integers $c_0 \le 6 < 2q$ and $e = \log_p s < s < 2q$ is coprime to $L$, and $\gcd(S_0, L) = 1$. Hence $(s^d - 1)/L$ is coprime to $L$, and $s^d \equiv 1 \pmod{L}$.

Define $\delta_u = (s^d - 1)/(d s^{d-1}) \in \widehat{R}$, which makes sense since $d s^{d-1} \in \widehat{R}^\times$. Writing $(s^d - 1) = L \cdot ((s^d - 1)/L)$ shows that $\delta_u \in L \widehat{R}^\times$; in particular $\delta_u^2 = 0$ in $\widehat{R}$ and $\widehat{u} = s - \delta_u \equiv s \pmod{L}$ lies in $\widehat{R}^\times$. Expanding $\widehat{u}^d = (s - \delta_u)^d$ in $\widehat{R}$ kills all terms of degree at least $2$ in $\delta_u$ and yields
\[
  \widehat{u}^d = s^d - d s^{d-1} \delta_u = s^d - (s^d - 1) = 1.
\]
Next, factor $q - \widehat{u}^2 = s^2 - \widehat{u}^2 = (s - \widehat{u})(s + \widehat{u}) = \delta_u (s + \widehat{u})$ in $\widehat{R}$. Since $s + \widehat{u} \equiv 2s \pmod{L}$ is a unit of $\widehat{R}$ and $\delta_u \in L \widehat{R}^\times$, their product $q - \widehat{u}^2$ lies in $L \widehat{R}^\times$. Finally, $\widehat{u} \equiv s \pmod{L}$ implies
\[
  q - \widehat{u}^{-2} \equiv s^2 - s^{-2} = \frac{q^2 - 1}{q} = \frac{(q - 1)(q + 1)}{q} \pmod{L}.
\]
Each of $q - 1$, $q + 1$, and $q$ is a positive integer at most $2q$ (indeed $q + 1 < 2q$), so $(q - 1)(q + 1)/q$ is invertible modulo $L$ and hence in $\widehat{R}$.
\end{proof}

\section{Kummer Interpolation and Two-Round Exponent Recovery}\label{sec:kummer}

Throughout this section, let $p \ge 3$ be an odd prime, let $s = p^e$ with $e \ge 1$, and put $q = s^2$, $k = \F_q$, $J = \F_{q^d}$, and $N = q^d - 1$ for an integer $d \ge 2$. Let
\[
  f_E(Z) = Z^3 + a_2 Z^2 + a_1 Z + a_0 \in k[Z]
\]
be a squarefree monic cubic polynomial. Define the quadratic character map on $k$ and the cubic nonresidue sample locus by
\begin{equation}\label{eq:omega-def}
  \chi_f(z) = f_E(z)^{(q-1)/2}, \qquad \Omega = \{z \in k : \chi_f(z) = -1\}.
\end{equation}
Whenever $f_E(z) = 0$, we have $\chi_f(z) = 0$, so $\Omega$ is disjoint from the roots of $f_E$. Fix a nonsquare $\eta_0 \in k^\times \setminus (k^\times)^2$; the smooth genus-one quadratic twist $E^{\mathrm{tw}} : \eta_0 y^2 = f_E(x)$ over $k$ has $1$ point at infinity, $r \le 3$ finite $k$-rational $2$-torsion points at the rational roots of $f_E$, and exactly $2$ affine $k$-rational points above each $z \in \Omega$. By Hasse's bound $\#E^{\mathrm{tw}}(k) \ge q + 1 - 2s$, we obtain the universal lower bound
\begin{equation}\label{eq:omega-size}
  |\Omega| = \frac{\#E^{\mathrm{tw}}(k) - 1 - r}{2} \ge \frac{q - 2s - 3}{2}.
\end{equation}

To handle both the degree-one linear factors arising when $4 \nmid n$ and the pulled-back degree-two quadratic factors arising when $4 \mid n$ in a single recovery theorem, we state our decoder for Frobenius-conjugate families of separable monic polynomials of degree $r_0 \in \{1, 2\}$.

\begin{theorem}[Unified Two-Round Kummer Recovery]\label{thm:kummer-two}
Let $d \ge 2$ and $r_0 \in \{1, 2\}$, set $\Delta_0 = 2 r_0 d$, and assume $s \ge 8\Delta_0 + 40$. Let $q_0 \in J[T]$ be a monic separable polynomial of degree $r_0$, and define its $q$-Frobenius conjugates $q_i = q_0^{(q^i)}$ for $0 \le i < d$. Assume that $q_0, q_1, \dots, q_{d-1}$ are pairwise coprime in $J[T]$, satisfy $q_i(0) \ne 0$, and are coprime to $f_E$ in $J[T]$. Given $p, s, d, f_E, q_0$ and the indexed evaluation table
\begin{equation}\label{eq:table-input}
  R(z) = \lambda\, q_0(z)^x \qquad (z \in \Omega)
\end{equation}
for an unknown integer $0 \le x < N$ and an unknown multiplier $\lambda \in J^\times$, a deterministic algorithm recovers $x$ in $O(q^3)$ field operations in $J$ by solving two linear systems over $J$. For every fixed base sample $z_0 \in \Omega$, the ratios $\{q_0(z)/q_0(z_0) : z \in \Omega\}$ generate the full multiplicative group $J^\times$.
\end{theorem}

Proving Theorem~\ref{thm:kummer-two} requires bounding the $s$-adic residue $[\ord_\xi W]_s$ of any nonzero polynomial $W \in J[T]$ of degree at most $\Delta_0 s$ that agrees on $\Omega$ with $G(z^s)$ for some $G \in J[Y]$ of degree at most $\Delta_0 s$. We give two independent proofs of this multiplicity estimate: an elementary one-dimensional polynomial proof when $E$ is ordinary and $s \ge (4\Delta_0 + 16)p$ in Section~\ref{sec:hasse-toeplitz}, and a geometric surface proof on $C \times C^{(s)}$ valid for every squarefree cubic and every $s \ge 8\Delta_0 + 40$ in Section~\ref{sec:graphs}.

\subsection{Hasse Coordinate Shift and Two-Level Toeplitz Multiplicity Bound}\label{sec:hasse-toeplitz}

Recall that an elliptic curve $E : y^2 = f_E(x)$ over a field $k$ of odd characteristic $p$ is ordinary if and only if its Hasse invariant
\[
  H_p(E) = [Z^{p-1}]\, f_E(Z)^{(p-1)/2} \in k
\]
is nonzero. Note that when $p = 3$, one has $(p-1)/2 = 1$ and $H_3(E) = a_2$, so every ordinary cubic in characteristic three retains a nonzero quadratic term $a_2 \in k^\times$. Our first lemma shows that Lucas's theorem makes the subleading $(p-2)$-nd coefficient of $f_E(Z + \tau)^{(p-1)/2}$ strictly linear in the horizontal shift $\tau$.

\begin{lemma}[Hasse Coordinate Shift via Lucas's Theorem]\label{lem:hasse-shift}
Let $f_E(Z) \in k[Z]$ be a monic cubic over a field $k$ of odd characteristic $p \ge 3$, and expand
\[
  f_E(Z)^{(p-1)/2} = \sum_{j=0}^{3(p-1)/2} c_j(0) Z^j \in k[Z].
\]
For every translation $\tau \in k$, put $f_\tau(Z) = f_E(Z + \tau)$ and write $f_\tau(Z)^{(p-1)/2} = \sum_{j=0}^{3(p-1)/2} c_j(\tau) Z^j$. Then $c_{p-1}(\tau) = c_{p-1}(0) = H_p(E)$ for all $\tau \in k$, and
\begin{equation}\label{eq:c-p-minus-2}
  c_{p-2}(\tau) = c_{p-2}(0) - H_p(E)\tau.
\end{equation}
Whenever $E$ is ordinary ($H_p(E) \ne 0$), the unique shift $\tau_* = c_{p-2}(0)/H_p(E) \in k$ satisfies $c_{p-1}(\tau_*) = H_p(E) \in k^\times$ and $c_{p-2}(\tau_*) = 0$.
\end{lemma}

\begin{proof}
Expanding $f_\tau(Z)^{(p-1)/2} = f_E(Z + \tau)^{(p-1)/2} = \sum_{j=0}^{3(p-1)/2} c_j(0) (Z + \tau)^j$ by the binomial theorem gives, for each $m \in \{p - 2, p - 1\}$,
\[
  c_m(\tau) = \sum_{j=m}^{3(p-1)/2} \binom{j}{m} c_j(0) \tau^{j-m}.
\]
Consider any summand index $j$ satisfying $p \le j \le \frac{3(p-1)}{2}$. Since $\frac{3(p-1)}{2} = p + \frac{p-3}{2} < 2p$, the base-$p$ representation of $j$ is $j = 1 \cdot p + j_0$ with low digit
\[
  0 \le j_0 \le \frac{p - 3}{2}.
\]
For every odd prime $p \ge 3$, we have $\frac{p-3}{2} < p - 2 < p - 1$. Meanwhile, $m \in \{p - 2, p - 1\}$ has base-$p$ representation $0 \cdot p + m$. Applying Lucas's theorem modulo $p$ yields
\[
  \binom{p + j_0}{m} \equiv \binom{1}{0}\binom{j_0}{m} = 0 \pmod{p}
  \qquad \Bigl(p \le j \le \tfrac{3(p-1)}{2},\ m \in \{p - 2, p - 1\}\Bigr).
\]
Every term with $j \ge p$ therefore vanishes in characteristic $p$. For $m = p - 1$, only $j = p - 1$ survives, giving $c_{p-1}(\tau) = c_{p-1}(0) = H_p(E)$. For $m = p - 2$, only $j = p - 2$ and $j = p - 1$ survive, giving
\[
  c_{p-2}(\tau) = c_{p-2}(0) + \binom{p-1}{p-2} c_{p-1}(0)\tau = c_{p-2}(0) - H_p(E)\tau,
\]
using $p - 1 \equiv -1 \pmod{p}$. Substituting $\tau_* = c_{p-2}(0)/H_p(E)$ when $H_p(E) \ne 0$ gives $c_{p-2}(\tau_*) = 0$.
\end{proof}

With the $(p-2)$-nd cluster cleared by $\tau_*$, we isolate the $(p-1)$-st Hasse cluster modulo $T^q - T$ and invert its $s$-power envelope in two truncated Toeplitz stages to deduce the elementary Kummer multiplicity bound.

\begin{lemma}[Elementary Kummer Root-Multiplicity Bound]\label{lem:kummer-mult}
Assume $E : y^2 = f_E(x)$ is ordinary ($H_p(E) \ne 0$). Let $\Delta_0 \ge 2$ be an integer and assume $s \ge (4\Delta_0 + 16)p$. Suppose $W, G \in J[T]$ satisfy $W \ne 0$, $\deg W \le \Delta_0 s$, $\deg G \le \Delta_0 s$, and
\begin{equation}\label{eq:pointwise-match}
  W(z) = G(z^s) \qquad (z \in \Omega).
\end{equation}
Then at every geometric point $\xi \in \overline{J}$ satisfying $f_E(\xi) \ne 0$, we have
\begin{equation}\label{eq:mult-bound}
  [\ord_\xi W]_s \le 2\Delta_0 + 5.
\end{equation}
\end{lemma}

\begin{proof}
Let $\tau_* \in k$ be the Hasse shift of Lemma~\ref{lem:hasse-shift}, and define $f(T) = f_E(T + \tau_*) \in k[T]$, $\widetilde{W}(T) = W(T + \tau_*)$, and $\widetilde{G}(Y) = G(Y + \tau_*^s)$. Whenever $t \in k$ satisfies $t + \tau_* \in \Omega$, Frobenius linearity $(t + \tau_*)^s = t^s + \tau_*^s$ gives $\widetilde{W}(t) = \widetilde{G}(t^s)$. Translation preserves $\deg \widetilde{W} = \deg W \le \Delta_0 s$, $\deg \widetilde{G} = \deg G \le \Delta_0 s$, $f(\xi - \tau_*) = f_E(\xi) \ne 0$, and $\ord_{\xi - \tau_*} \widetilde{W} = \ord_\xi W$. Replacing $(f_E, W, G, \xi)$ by $(f, \widetilde{W}, \widetilde{G}, \xi - \tau_*)$, we assume henceforth that $f(T)^{(p-1)/2} = \sum_{m=0}^{3(p-1)/2} c_m T^m$ satisfies $c_{p-1} = H_p(E) \in k^\times$ and $c_{p-2} = 0$.

\paragraph{Step 1: Exact Kummer indicator modulo $T^q - T$.}
Note that $s \ge (4\Delta_0 + 16)p > p$ implies $e \ge 2$, so $p \mid s$. Define
\[
  U(T) = f(T)^{(s+1)/2} \in k[T], \qquad V(Y) = f^{(s)}(Y)^{(s+1)/2} \in k[Y].
\]
At every $t \in k$, we have $f^{(s)}(t^s) = f(t)^s$ and thus
\[
  V(t^s) = f(t)^{s(s+1)/2} = f(t)^{(q-1)/2} f(t)^{(s+1)/2} = \chi_f(t) U(t),
\]
which holds at roots of $f$ as well since both sides vanish. Hence $U(t) - V(t^s)$ equals $2 U(t)$ for $t \in \Omega$ and vanishes for all $t \in k \setminus \Omega$. Multiplying \eqref{eq:pointwise-match} by $U(t) - V(t^s)$ gives $(U(t) - V(t^s)) W(t) = (U(t) - V(t^s)) G(t^s)$ for every $t \in k$. Since $T^q - T = \prod_{t \in k} (T - t)$ is separable, we obtain the polynomial congruence
\begin{equation}\label{eq:kummer-mod}
  \bigl(U(T) - V(T^s)\bigr) W(T) \equiv U(T) G(T^s) - V(T^s) G(T^s) \pmod{T^q - T}.
\end{equation}

\paragraph{Step 2: Right-hand compression and $(p-1)$-st cluster isolation.}
Put $\ell = \Delta_0 + 2$, and let $\cA_\ell \subset J[T]$ denote the $J$-linear subspace of polynomials supported on monomials $T^m$ with $[m]_s < \ell$. Since $\deg V = \frac{3(s+1)}{2} < 2s$ and $\deg G \le \Delta_0 s$, every monomial $T^{js}$ appearing in $G(T^s)$ or $V(T^s) G(T^s)$ has $0 \le j \le (\Delta_0 + 2)s - 1$. Writing $j = hs + i$ with $0 \le i < s$ gives $0 \le h \le \Delta_0 + 1 < \ell$, and $T^q \equiv T \pmod{T^q - T}$ gives
\[
  T^{js} = T^{hq + is} \equiv T^{is + h} \pmod{T^q - T}.
\]
Applying this reduction termwise to $G(T^s)$ and $V(T^s) G(T^s)$ yields polynomials $A, B \in \cA_\ell$ of degrees at most $q - s + \Delta_0 + 1$ such that $Z(T) = U(T) A(T) - B(T)$ is congruent to the right-hand side of \eqref{eq:kummer-mod} modulo $T^q - T$. Notice that $\deg(UA) \le q + \frac{s}{2} + \Delta_0 + \frac{5}{2}$, so reducing $Z(T)$ modulo $T^q - T$ to degree at most $q - 1$ alters only exponents in $[1, \frac{s}{2} + \Delta_0 + 3]$.

To analyze the left-hand side of \eqref{eq:kummer-mod}, write $\frac{s+1}{2} = a + \frac{p-1}{2}\cdot \frac{s}{p}$ with $a = \frac{s/p + 1}{2}$, so that
\begin{equation}\label{eq:UV-clusters}
  U(T) = f(T)^a \sum_{m=0}^{3(p-1)/2} c_m^{s/p} T^{m s/p}, \qquad
  V(T^s) = \bigl(f^{(s)}(T^s)\bigr)^a \sum_{m=0}^{3(p-1)/2} c_m^{q/p} T^{m q/p}.
\end{equation}
Examine each contribution to $(U(T) - V(T^s)) W(T)$ modulo $T^q - T$:
\begin{enumerate}[label=(\arabic*)]
\item The term $U(T) W(T)$ has degree at most $(\Delta_0 + 2)s$.
\item Since $c_{p-2} = 0$, the $m = p - 2$ summand of $V(T^s) W(T)$ is identically zero. Every summand with $0 \le m \le p - 3$ has maximum exponent at most
\[
  \frac{p - 3}{p} q + 3as + \Delta_0 s = \frac{p - 3/2}{p} q + \Bigl(\Delta_0 + \frac{3}{2}\Bigr)s < q.
\]
\item Since $\deg(V(T^s) W(T)) \le \frac{3}{2}q + (\Delta_0 + \frac{3}{2})s < 2q - 1$, every monomial of $V(T^s) W(T)$ of exponent $E \ge q$ wraps via $T^q \equiv T$ to $E - (q - 1)$, which is at most
\[
  \frac{1}{2}q + \Bigl(\Delta_0 + \frac{3}{2}\Bigr)s + 1 \le \frac{p - 3/2}{p} q + \Bigl(\Delta_0 + \frac{3}{2}\Bigr)s + 1
\]
for all $p \ge 3$.
\end{enumerate}
Consequently, across the upper exponent window
\[
  \mathcal{I} = \left[\frac{p - 1}{p}q - \frac{q}{2p} + \Bigl(\Delta_0 + \frac{3}{2}\Bigr)s + 2,\ \ q - 1\right],
\]
all coefficients of $Z(T)$ coincide with those of the unwrapped $(p-1)$-st cluster
\[
  Z_1(T) = -c_{p-1}^{q/p}\, T^{\frac{p-1}{p}q} \bigl(f^{(s)}(T^s)\bigr)^a W(T).
\]

\paragraph{Step 3: Two-level truncated Toeplitz inversion.}
Since $f \in k[T]$ is squarefree of degree $3$, either $f(0) \ne 0$ or $f(T) = T \tilde{f}(T)$ with $\tilde{f}(0) = f'(0) \ne 0$ (the latter occurs, for example, on ordinary $j(E) = 1728$ models when $p \equiv 1 \pmod{4}$). Put $\tilde{f} = f$ and $\delta = 0$ when $f(0) \ne 0$, and put $\delta = 1$ when $f(0) = 0$; in both cases $\tilde{f}(0) \in k^\times$ and $f(T)^a = T^{\delta a} \tilde{f}(T)^a$. Let
\[
  \Phi(Y) = \bigl(\tilde{f}^{(s)}(Y)\bigr)^{-a} \bmod Y^{\Delta_0 + 3} \in k[Y]
\]
be the truncated power-series inverse of $(\tilde{f}^{(s)}(Y))^a$, so $\deg_Y \Phi \le \Delta_0 + 2$ and $\Phi(Y)(\tilde{f}^{(s)}(Y))^a \equiv 1 \pmod{Y^{\Delta_0+3}}$. Multiplication by $\Phi(T^s)$ shifts exponents by multiples of $s$ and therefore preserves $\cA_\ell$, giving
\[
  Z_\Phi(T) := \Phi(T^s) Z(T) = U(T)\bigl(\Phi(T^s) A(T)\bigr) - \bigl(\Phi(T^s) B(T)\bigr) \in U\cA_\ell + \cA_\ell.
\]
Decompose $Z(T) = Z_1(T) + E_{\mathrm{low}}(T) + E_{\mathrm{high}}(T)$, where $E_{\mathrm{low}}$ is supported strictly below $\mathcal{I}$ and $E_{\mathrm{high}}$ is supported at exponents at least $q$. With $q_* = \frac{p-1}{p}q + \delta a s$, multiplying by $\Phi(T^s)$ gives
\[
  \Phi(T^s) Z_1(T) = -c_{p-1}^{q/p} T^{q_*} W(T) + R_{\mathrm{high}}(T),
\]
where $R_{\mathrm{high}}$ is supported at exponents at least $q_* + (\Delta_0 + 3)s$, $\Phi(T^s) E_{\mathrm{high}}$ is supported at exponents at least $q$, and $\deg(\Phi(T^s) E_{\mathrm{low}})$ is at most
\[
  \frac{p - 1}{p}q - \frac{q}{2p} + \Bigl(2\Delta_0 + \frac{7}{2}\Bigr)s + 1 \le q_* - 3s,
\]
using $s \ge (4\Delta_0 + 16)p \implies \frac{q}{2p} \ge (2\Delta_0 + 8)s$. Likewise $q - (q_* + \Delta_0 s) \ge \frac{q}{2p} - (\Delta_0 + \frac{1}{2})s \ge 3s$. Hence $-c_{p-1}^{q/p} T^{q_*} W(T)$ sits inside $Z_\Phi(T)$ on $[q_*, q_* + \Delta_0 s]$ at distance at least $3s$ from all other nonzero monomials of $Z_\Phi(T)$.

To deduce $W \in U\cA_\ell + \cA_\ell$, set $s_* = \frac{p-1}{p}s + \delta a$ and $J_0 = [s_*, s_* + \ell)$. Since $s \ge (4\Delta_0 + 16)p$ and $p \ge 3$, we have $s_* + \ell < s$ and $\frac{s}{2} + \ell + \frac{1}{2} < s_*$. Writing $\pr_I$ for projection onto monomials $T^m$ with $[m]_s \in I$, for any $A_0, B_0 \in \cA_\ell$ the clusters $m \le p - 3$ and wrapped clusters $m \ge p$ of $U A_0$ land at residues strictly below $s_*$, while $B_0$ has residues in $[0, \ell)$ disjoint from $J_0$. Thus
\[
  T^{-s_*} \pr_{J_0}(U A_0 + B_0) = c_{p-1}^{s/p} \pr_{[0,\ell)}\bigl(\tilde{f}(T)^a A_0(T)\bigr).
\]
Put $\psi(T) = c_{p-1}^{-s/p} (\tilde{f}(T)^{-a} \bmod T^\ell) \in k[T]$ and define the linear operators
\[
  \mathcal{Q}(S) = \pr_{[0,\ell)}\bigl(\psi(T) T^{-s_*} \pr_{J_0}(S)\bigr), \qquad
  \mathcal{D}(S) = \bigl(1 - \pr_{[0,\ell)}\bigr)\bigl(S - U(T)\mathcal{Q}(S)\bigr).
\]
Since $2\ell < s$, we have $\mathcal{Q}(U A_0 + B_0) = A_0$ and $\ker \mathcal{D} = U\cA_\ell + \cA_\ell$. The operator $\mathcal{D}$ commutes with multiplication by $T^s$, and since $s_* \le s - 1$, $\deg \psi \le \ell - 1$, and $\deg U = \frac{3(s+1)}{2} < 2s - \ell$, every monomial produced by $\mathcal{D}(T^m)$ has exponent in $[m - (s - 1),\, m + 2s - 1] \subset (m - s,\, m + 2s)$. In particular, $\mathcal{D}$ shifts exponents by strictly less than $3s$ in magnitude. Since $\mathcal{D}(Z_\Phi) = 0$, $s \mid q_*$, and $-c_{p-1}^{q/p} T^{q_*} W(T)$ is separated by at least $3s$ from the rest of $Z_\Phi$, no cross-cancellation can occur and we obtain $\mathcal{D}(T^{q_*} W) = 0$, whence $\mathcal{D}(W) = 0$ and
\begin{equation}\label{eq:W-short}
  W(T) = U(T) A_1(T) + B_1(T) \qquad (A_1, B_1 \in \cA_\ell).
\end{equation}

\paragraph{Step 4: Local Kummer norm parity.}
Pass to the finite extension $J(\xi)$ and write $A_1(T) = \sum_{i<\ell} T^i P_i(T^s)$ and $B_1(T) = \sum_{i<\ell} T^i Q_i(T^s)$ with $P_i, Q_i \in J[Y]$. Let $r \ge 0$ be the minimum order of vanishing at $Y = \xi^s$ among all nonzero polynomials in $\{P_i, Q_i\}_{i<\ell}$. Dividing \eqref{eq:W-short} by $(T^s - \xi^s)^r = (T - \xi)^{sr}$ and reducing modulo $(T - \xi)^s$ over $J(\xi)$ yields
\[
  \frac{W(T)}{(T - \xi)^{sr}} \equiv U(T) P(T) + Q(T) \pmod{(T - \xi)^s},
\]
where $P, Q \in J(\xi)[T]$ satisfy $\deg P, \deg Q < \ell$ and $(P, Q) \ne (0, 0)$. Using $U(T)^2 = f(T)^{s+1} \equiv f(\xi)^s f(T) \pmod{(T - \xi)^s}$, multiply by the conjugate $Q(T) - U(T) P(T)$:
\[
  \bigl(Q(T) + U(T) P(T)\bigr)\bigl(Q(T) - U(T) P(T)\bigr)
  \equiv Q(T)^2 - f(\xi)^s f(T) P(T)^2 \pmod{(T - \xi)^s}.
\]
The polynomial $K(T) = Q(T)^2 - f(\xi)^s f(T) P(T)^2 \in J(\xi)[T]$ cannot vanish identically: if $P = 0$ then $K = Q^2 \ne 0$, whereas if $P \ne 0$ then $f(\xi) \ne 0$ and $\deg f = 3$ make $\deg(f(\xi)^s f P^2) = 3 + 2\deg P$ odd while $\deg(Q^2) = 2\deg Q$ is even. Finally, $\deg K \le 3 + 2(\ell - 1) = 2\Delta_0 + 5 < s$ implies $\ord_\xi K \le 2\Delta_0 + 5$. Since $Q - U P$ is regular at $\xi$, it follows that $0 \le \ord_\xi W - sr \le 2\Delta_0 + 5$, establishing \eqref{eq:mult-bound}.
\end{proof}

\subsection{Geometric Refinement via Two Frobenius Graphs}\label{sec:graphs}

Lemma~\ref{lem:kummer-mult} already suffices for fixed-characteristic polynomial time at $q = O(p^4 n^2)$. To eliminate the extra factor of $p$ in the threshold on $s$ and reach $q = O(p^2 n^2)$ (including $e = 1, q = p^2$ whenever $p \ge 8\Delta_0 + 40$), we adapt the two-Frobenius-graph surface argument of \cite[Section~24]{ZhangBinary26} to odd characteristic by multiplying both graph sections by the defining cubic so they vanish and glue across the $2$-torsion branch points, while shifting the bundle parameter by at most $1$ to keep the pullback degree prime to $p$.

\begin{lemma}[Geometric Kummer Root-Multiplicity Bound]\label{lem:graph-mult}
Let $s = p^e$ with $e \ge 1$, $q = s^2$, $k = \F_q$, and let $f_E \in k[T]$ be any squarefree monic cubic. Let $\Delta_0 \ge 2$ and assume $s \ge 8\Delta_0 + 40$. Suppose $W, G \in J[T]$ satisfy $W \ne 0$, $\deg W \le \Delta_0 s$, $\deg G \le \Delta_0 s$, and $W(z) = G(z^s)$ for all $z \in \Omega$. Choose $b \in \{\Delta_0 + 4, \Delta_0 + 5\}$ such that $p \nmid a$, where $a = s + 1 - 2b$. Then at every geometric point $\xi \in \overline{J}$ satisfying $f_E(\xi) \ne 0$,
\begin{equation}\label{eq:graph-bound}
  [\ord_\xi W]_s \le 2b \le 2\Delta_0 + 10.
\end{equation}
\end{lemma}

\begin{proof}
The two candidates $s + 1 - 2(\Delta_0 + 4)$ and $s + 1 - 2(\Delta_0 + 5)$ for $a$ differ by $2$, which is invertible modulo the odd prime $p$. Thus at least one choice satisfies $p \nmid a$, and $s \ge 8\Delta_0 + 40 \ge 8b$ gives $a > 0$.

Work over an algebraic closure $\overline{J}$, fix a nonsquare $\eta_0 \in k^\times \setminus (k^\times)^2$, and consider the smooth elliptic curve $C : y^2 = \eta_0 f_E(z)$ with origin $O$. Its $k$-rational point set $C(k)$ consists of $O$, the $k$-rational roots of $f_E$, and two points above each $z \in \Omega$, of total cardinality $t = \#C(k) \ge (s - 1)^2$. Let $C' = C^{(s)}$ with horizontal coordinate $z'$ and origin $O'$, and let $u : C \to C'$ and $v : C' \to C$ denote the relative $s$-power Frobenius morphisms. On the smooth projective surface $C \times C'$, the graphs $\Gamma_u$ and $\Gamma_v$ have zero tangent differentials along their respective domain factors and satisfy $v \circ u = \pi_q$, so $\Gamma_u \cap \Gamma_v$ is a reduced zero-dimensional scheme of length $t$ indexed by $C(k)$.

Define the line bundles
\[
  \cL = \cO_C(2b[O]) \boxtimes \cO_{C'}(2b[O']), \qquad \cM = \cL(-\Gamma_u - \Gamma_v).
\]
Prescribe on $\Gamma_u$ and $\Gamma_v$ the respective polynomial expressions
\[
  f_E(z) W(z), \qquad f_E^{(s)}(z')^s G(z').
\]
Since $z$ and $z'$ have double poles at $O$ and $O'$, the restricted bundles $\cL|_{\Gamma_u} \simeq \cO_C(2b(s + 1)[O])$ and $\cL|_{\Gamma_v} \simeq \cO_{C'}(2b(s + 1)[O'])$ admit as regular sections vanishing at $(O, O')$ all polynomials of degrees strictly less than $b(s + 1)$. Here $\deg_z(f_E W) \le \Delta_0 s + 3$ and $\deg_{z'}((f_E^{(s)})^s G) \le (\Delta_0 + 3)s$ are both strictly smaller than $(\Delta_0 + 4)(s + 1) \le b(s + 1)$, so both sections are regular and agree at $(O, O')$. At every finite intersection point $(P, u(P)) \in \Gamma_u \cap \Gamma_v$ with $z_0 = z(P) \in k$ and $z'_0 = z_0^s$, we have
\[
  f_E^{(s)}(z'_0)^s = f_E^{(s)}(z_0^s)^s = f_E(z_0)^q = f_E(z_0).
\]
If $f_E(z_0) = 0$, both sections vanish; if $f_E(z_0) \ne 0$, then $z_0 \in \Omega$ and $W(z_0) = G(z_0^s)$ gives $f_E(z_0) W(z_0) = f_E^{(s)}(z'_0)^s G(z'_0)$. Transversality of $\Gamma_u \cap \Gamma_v$ therefore glues the two prescriptions into a regular section of $\cL|_{\Gamma_u \cup \Gamma_v}$.

Next we verify $H^1(C \times C', \cM) = 0$. Since $\Gamma_u^2 = \Gamma_v^2 = 0$, $\cL \cdot \Gamma_u = \cL \cdot \Gamma_v = 2b(s + 1)$, and $s \ge 8b$, the self-intersection satisfies
\[
  \frac{\cM^2}{2} = t - 4b(s + 1) + 4b^2 \ge (s - 1)^2 - 4b(s + 1) + 4b^2 > 0.
\]
Along each fiber $C \times \{P'\}$, $\cM$ restricts to degree $2b - (s + 1) = -a < 0$ with divisor sum $-(\widehat{u} + v)(P')$, where $\widehat{u} : C' \to C$ is the dual isogeny of $u$. Pulling back along the finite morphism $\mu : C \times C' \to C \times C'$ of degree $a^2$ given by
\[
  \mu(P, P') = \bigl(P + (\widehat{u} + v)(P'),\, [a]P'\bigr)
\]
cancels the fiber divisor sum, so the theorem of the see-saw yields $\mu^*\cM \simeq \cO_C(-a[O]) \boxtimes \cB$ for a line bundle $\cB$ on $C'$ with $-a \deg \cB = a^2(\cM^2/2) > 0$, forcing $\deg \cB < 0$. On elliptic curves, negative-degree line bundles have no nonzero global sections, so $H^0(C, \cO_C(-a[O])) = 0$ and $H^0(C', \cB) = 0$; the K\"unneth decomposition
\[
  H^1(C \times C', \mu^*\cM) \simeq \bigl(H^1(C, \cO_C(-a[O])) \otimes H^0(C', \cB)\bigr) \oplus \bigl(H^0(C, \cO_C(-a[O])) \otimes H^1(C', \cB)\bigr)
\]
therefore gives $H^1(C \times C', \mu^*\cM) = 0$. As $p \nmid a$, the degree $a^2$ is invertible in $\overline{J}$, so $\frac{1}{a^2}\Tr_\mu$ splits $\cO_{C \times C'} \hookrightarrow \mu_*\cO_{C \times C'}$ and forces $H^1(C \times C', \cM) = 0$. The restriction exact sequence extends the glued section to a global section $\Sigma \in H^0(C \times C', \cL)$.

Finally, pick $P_\xi \in C(\overline{J})$ above $\xi$. Since $f_E(\xi) \ne 0$, the horizontal map $z$ is unramified at $P_\xi$ and $f_E(z)$ is a local unit there. Choose a basis $\{\sigma_j\}_{j=0}^{2b-1}$ of $H^0(C, \cO_C(2b[O]))$ with strictly increasing vanishing orders $0 \le m_0 < m_1 < \dots < m_{2b-1} \le 2b$ at $P_\xi$, and expand $\Sigma = \sum_{j=0}^{2b-1} \sigma_j \boxtimes \tau_j$. Restricting $\Sigma$ to $\Gamma_u$ expresses $f_E(z) W(z) = \sum_j \sigma_j \cdot (\tau_j \circ u)$. Every nonzero pullback $\tau_j \circ u$ vanishes at $P_\xi$ to an order divisible by $s$, while $2b < s$ places the integers $m_j$ in pairwise distinct residue classes modulo $s$. Thus the minimum vanishing order among the nonzero summands cannot cancel, proving $[\ord_\xi W]_s = [\ord_{P_\xi}(f_E(z) W(z))]_s \le 2b$.
\end{proof}

\subsection{Two-Round Decoding with Centered Odd-Base Carries}\label{sec:two-rounds}

Using Lemma~\ref{lem:graph-mult} (or Lemma~\ref{lem:kummer-mult} whenever $E$ is ordinary and $s \ge (4\Delta_0 + 16)p$), we now prove Theorem~\ref{thm:kummer-two}.

\begin{proof}[Proof of Theorem~\ref{thm:kummer-two}]
Set $D_0 = r_0 d$, so $\Delta_0 = 2 D_0$, and put $g_i(T) = q_i^{(s)}(T)$ for $0 \le i < d$, together with the norm products
\[
  F(T) = \prod_{i=0}^{d-1} q_i(T), \qquad F_1(T) = \prod_{i=0}^{d-1} g_i(T) = F^{(s)}(T).
\]
Under $q$-power Frobenius on $J/k$, the factors $q_0, \dots, q_{d-1}$ permute cyclically, so $F, F_1 \in k[T]$ both have degree $D_0$. By hypothesis, the $D_0$ geometric roots of $F$ are pairwise distinct, nonzero, and satisfy $f_E(\xi) \ne 0$. On the Frobenius-twisted cubic $f_E^{(s)}$, whose nonresidue locus in $k$ is $\Omega^{(s)} = \{z^s : z \in \Omega\}$, the $D_0$ geometric roots $\xi^s$ of $F_1$ are likewise pairwise distinct, nonzero, and satisfy $f_E^{(s)}(\xi^s) = f_E(\xi)^s \ne 0$.

\paragraph{Round 1: Coarse digit residues.}
Expand $x \in [0, N)$ in mixed base $(q, s)$ as
\[
  x = \sum_{i=0}^{d-1} (s a_i + b_i) q^i \qquad (0 \le a_i, b_i < s).
\]
For every $z \in k$, we have $q_0(z)^{q^i} = q_i(z)$ and $q_i(z)^s = g_i(z^s)$. Form the homogeneous-plus-normalization linear system over $J$ in the coefficients of $D, A \in J[T]$ given by
\begin{equation}\label{eq:round1-sys}
  D(z^s) = R(z) A(z) \quad (z \in \Omega), \qquad D(0) = 1, \qquad \deg D, \deg A \le D_0 s.
\end{equation}
Since $q_i(0) \ne 0$, setting $c_D = \prod_{i=0}^{d-1} g_i(0)^{-(a_i + 1)} \in J^\times$ exhibits the canonical solution
\begin{equation}\label{eq:particular}
  D_{\mathrm{can}}(T) = c_D \prod_{i=0}^{d-1} g_i(T)^{a_i + 1}, \qquad
  A_{\mathrm{can}}(T) = c_D \lambda^{-1} \prod_{i=0}^{d-1} q_i(T)^{s - b_i},
\end{equation}
using $\prod_{i=0}^{d-1} q_i(z)^q = \prod_{i=0}^{d-1} q_i(z)$ for $z \in k$. By \eqref{eq:omega-size} and $s \ge 8\Delta_0 + 40 = 16 D_0 + 40$, the sample count satisfies
\[
  |\Omega| \ge \frac{q - 2s - 3}{2} > D_0 s.
\]
Hence every solution $(D, A)$ of \eqref{eq:round1-sys} satisfies $D \ne 0$ and $A \ne 0$. Compute any solution $(D, A)$ by Gaussian elimination over $J$, and extract by repeated polynomial division the exact factor multiplicities
\[
  \nu_i = \max\{m \ge 0 : g_i(T)^m \mid D(T)\}, \qquad
  \mu_i = \max\{m \ge 0 : q_i(T)^m \mid A(T)\} \qquad (0 \le i < d).
\]
Introduce the auxiliary polynomials
\[
  W(T) = D(T) \prod_{i=0}^{d-1} g_i(T)^{s - a_i}, \qquad
  G(Y) = \lambda A(Y) \prod_{i=0}^{d-1} q_i(Y)^{b_i + 1},
\]
both nonzero of degree at most $2 D_0 s = \Delta_0 s$, which satisfy
\begin{equation}\label{eq:WG-match}
  W(z^s) = G(z) \qquad (z \in \Omega).
\end{equation}
Put $e_0 = 2\Delta_0 + 10$. Applying Lemma~\ref{lem:graph-mult} to $G(z) = W(z^s)$ on $\Omega$ bounds $[\ord_\xi G]_s \le e_0$ at every root $\xi$ of $q_i$. Since $q_i$ is separable, $\mu_i = \min_{q_i(\xi)=0} \ord_\xi A$ and $\mu_i + b_i + 1 = \min_{q_i(\xi)=0} \ord_\xi G$. Writing each $\ord_\xi G = k_\xi s + r_\xi$ with $k_\xi \ge 0$ and $0 \le r_\xi \le e_0 < s$, the minimum over $\xi$ also has least residue modulo $s$ in $[0, e_0]$, giving $[\mu_i + b_i + 1]_s \le e_0$. Rewriting \eqref{eq:WG-match} as $W(t) = G(t^s)$ for all $t \in \Omega^{(s)}$ (using $t^{s^2} = t^q = t$ on $k$) and applying Lemma~\ref{lem:graph-mult} to $(f_E^{(s)}, \Omega^{(s)})$ similarly gives $[\ord_{\xi^s} W]_s \le e_0$ at every root $\xi^s$ of $g_i$, whence $[\nu_i - a_i]_s \le e_0$.

\paragraph{Round 2: Centered shift and exact recovery.}
Set the odd-base midpoint $c = (s - 1)/2$ and form the known shift exponent
\[
  H = \left[\sum_{i=0}^{d-1} (s u_i + v_i) q^i\right]_N, \qquad
  u_i = [c - \nu_i]_s, \quad v_i = [c + \mu_i + 1]_s.
\]
Compute the shifted table $R'(z) = R(z) q_0(z)^H = \lambda q_0(z)^{x'}$ on $\Omega$, where $x' = [x + H]_N = \sum_{i=0}^{d-1} (s a'_i + b'_i) q^i$. In base-$s$ addition modulo $N = s^{2d} - 1$, each of the $2d$ digit positions (including digit $0$ via the end-around carry) receives an incoming carry in $\{0, 1\}$. Put $\delta_i = [\nu_i - a_i]_s \in [0, e_0]$ and $\varepsilon_i = [\mu_i + b_i + 1]_s \in [0, e_0]$, so $b_i + v_i \equiv c + \varepsilon_i \pmod{s}$ and $a_i + u_i \equiv c - \delta_i \pmod{s}$. Since $s \ge 8\Delta_0 + 40 > 2 e_0 + 3$, we have $c + \varepsilon_i + 1 \le c + e_0 + 1 < s$ and $c - \delta_i \ge c - e_0 > 0$, so neither shifted digit wraps modulo $s$:
\[
  c - e_0 \le a'_i \le c + 1, \qquad c \le b'_i \le c + e_0 + 1.
\]
Consequently $s - a'_i \ge c \ge e_0 + 1$ and $b'_i + 1 \ge c + 1 \ge e_0 + 1$.

Now solve \eqref{eq:round1-sys} on $R'$, selecting a solution $(D, A)$ of minimum left degree $\deg D$ in a single ordered Gaussian elimination (placing columns of $A$ before columns of $D$ ordered by ascending degree). Form $W'$ and $G'$ for the shifted digits $a'_i, b'_i$. At every root $\xi^s$ of $g_i$ we have $\ord_{\xi^s} W' \ge s - a'_i > e_0$, and at every root $\xi$ of $q_i$ we have $\ord_\xi G' \ge b'_i + 1 > e_0$. By Lemma~\ref{lem:graph-mult}, every such multiplicity is at least $s$, so $F_1^s \mid W'$ and $F^s \mid G'$. Since $F \in k[T]$ satisfies $F_1(z^s) = F(z)^s$ and $F_1(z^s)^s = F(z)$ on $k$, both reduced pairs $(W'/F_1, G'/F^s)$ and $(W'/F_1^s, G'/F)$ satisfy \eqref{eq:WG-match}. If any root multiplicity of $W'$ or $G'$ equaled $s$ exactly, one of these reduced pairs would have multiplicity $s - 1 > e_0$, contradicting Lemma~\ref{lem:graph-mult}. Thus every multiplicity is at least $s + 1$, forcing $\prod_{i=0}^{d-1} g_i^{a'_i + 1} \mid D$ and $\prod_{i=0}^{d-1} q_i^{s - b'_i} \mid A$. Minimality of $\deg D$ together with $D(0) = 1$ forces $D = D_{\mathrm{can}}$, and agreement at $|\Omega| > D_0 s$ points forces $A = A_{\mathrm{can}}$. Repeated division by $g_i$ and $q_i$ reads off $a'_i + 1$ and $s - b'_i$, determining $x'$ and $x = [x' - H]_N$.

Each linear system over $J$ has $|\Omega| < q$ equations in $2 D_0 s + 2 < 2q$ unknowns, so elimination, table shifting, and polynomial divisions take $O(q^3)$ operations in $J$. Finally, if $\{q_0(z)/q_0(z_0) : z \in \Omega\}$ generated a proper subgroup of $J^\times$ of index $r > 1$, then $m = N/r \in (0, N)$ would satisfy $q_0(z)^m = q_0(z_0)^m$ across $\Omega$, making the constant table $R(z) = 1$ realizable by both $(x = 0, \lambda = 1)$ and $(x = m, \lambda = q_0(z_0)^{-m})$, contradicting unique recovery.
\end{proof}

\section{Auxiliary Curves, Volcano Ascension, and the Dual \texorpdfstring{$2$}{2}-Isogeny Pullback}\label{sec:curves}

Throughout this section, let $p \ge 3$ be an odd prime and $n \ge 1$, choose $(d, r_0, \Delta_0, s, q, S_0, L)$ according to \eqref{eq:params-odd}--\eqref{eq:smooth-rough}, and assume $L > 1$. Write $k = \F_q$, $k_i = \F_{q^i}$, $J = \F_{q^d}$, $M = p^n - 1 = S_0 L$, and $N = q^d - 1$. Our goal in this section is to assemble an auxiliary ordinary curve $E/k$, its degree-$d$ quotient $\varphi : E \to E_1 = E/\langle Q \rangle$, the Lang fiber presentation $J = k(\alpha)$, and a unified pullback from an interpolation sample locus onto the raw twist locus of $E$ covering both parity regimes $4 \nmid n$ and $4 \mid n$.

\begin{theorem}[Unified Curve and Pullback Package]\label{thm:curve-pkg}
Assume $L > 1$. There exist an ordinary elliptic curve $E : y^2 = f_E(x)$ over $k$ of cyclic rational group $E(k) \cong \Z/m\Z$ with $q < m \le q + 16d$, a point $Q \in E(k)$ of order $d$, a separable degree-$d$ quotient isogeny $\varphi : E \to E_1 = E/\langle Q \rangle$ over $k$, a Lang fiber point $P = (\alpha, \beta) \in E(J)$ satisfying $\pi_q(P) = P + Q$ and $J = k(\alpha)$, a raw sample subset $\Omega_* \subseteq \Omega$, an ordinary cubic $f_{\mathrm{int}} \in k[T]$ with nonresidue locus $\Omega_{\mathrm{int}} \subseteq k$, a separable monic polynomial $q_0 \in J[T]$ of degree $r_0$, and a surjection $\varpi : \Omega_{\mathrm{int}} \twoheadrightarrow \Omega_*$ satisfying:
\begin{enumerate}[label=(\roman*)]
\item On the quadratic twist $X = E_1^{\mathrm{tw}}$, the doubled subgroup $T_0 = 2 X(k)$ has odd cardinality, there exists a nonzero rational $2$-torsion point $b \in X[2](k) \setminus T_0$, and every $z \in \Omega_*$ lifts to a twist point $U_z \in E^{\mathrm{tw}}(k)$ whose quotient image $\varphi(U_z)$ lies in $T_0 \setminus \{O\}$.
\item The pair $(f_{\mathrm{int}}, q_0)$ satisfies all hypotheses of Theorem~\ref{thm:kummer-two} over $(k, J)$ with degree $r_0$.
\item Fix any base sample $z_{\mathrm{int}, 0} \in \Omega_{\mathrm{int}}$ and set $z_0 = \varpi(z_{\mathrm{int}, 0}) \in \Omega_*$. For every integer $a \ge 0$, we have
\begin{equation}\label{eq:unified-pullback-power}
  \left(\frac{\alpha - \varpi(z)}{\alpha - z_0}\right)^{(N/L)a}
  = \left(\frac{q_0(z)}{q_0(z_{\mathrm{int}, 0})}\right)^{(N/L)a}
  \qquad (z \in \Omega_{\mathrm{int}}).
\end{equation}
\end{enumerate}
\end{theorem}

We establish Theorem~\ref{thm:curve-pkg} in three steps: first constructing the cyclic floor curve $E/k$ and its synchronized Lang fiber extension in Section~\ref{sec:floor-lang}, next proving floor-to-overorder ascension on the $2$-isogeny volcano in Section~\ref{sec:volcano}, and finally proving the dual $2$-isogeny pullback and denominator cancellation for $4 \mid n$ in Section~\ref{sec:dual-pullback}.

\subsection{Cyclic Floor Curves and Lang Fiber Extensions}\label{sec:floor-lang}

We first select an admissible point count $m = \#E(k)$ in the Hasse interval above $q$ whose $2$-adic valuation matches the parity regime of $n$ while avoiding traces divisible by $p$.

\begin{lemma}[Existence of Cyclic Floor Curves of Prescribed Parity]\label{lem:curve-exist}
Let $d$ and $q = s^2$ satisfy \eqref{eq:params-odd}--\eqref{eq:s-bound}.
\begin{enumerate}[label=(\roman*)]
\item If $4 \nmid n$, so that $2 \parallel d$, there exists an odd integer $\mu$ such that $m = \mu d$ satisfies $q < m \le q + 4d$, $m \equiv 2 \pmod{4}$, and $p \nmid (q + 1 - m)$.
\item If $4 \mid n$, so that $4 \mid d$, there exists an integer $\mu$ such that $m = 8\mu d$ satisfies $q < m \le q + 16d$, $8d \mid m$, and $p \nmid (q + 1 - m)$.
\end{enumerate}
In both cases, $(q + 1 - m)^2 < 4q$ and there exists an ordinary elliptic curve $E/k$ given by a squarefree monic cubic $y^2 = f_E(x) = x^3 + a_2 x^2 + a_1 x + a_0$ whose rational group $E(k)$ is cyclic of order $m$. In particular, $\#E[2](k) = 2$.
\end{lemma}

\begin{proof}
For part~(i), let $\mu_0$ be the least odd integer with $\mu_0 d > q$, so $q < \mu_0 d \le q + 2d$, and consider the two consecutive candidates $m_1 = \mu_0 d$ and $m_2 = (\mu_0 + 2)d$. Since $2 \parallel d$ and $\mu_0$ is odd, both candidates satisfy $m_j \equiv 2 \pmod{4}$. Modulo $p$, the Frobenius trace satisfies $q + 1 - m_j \equiv 1 - m_j \pmod{p}$. If $p \mid d$, then $m_1 \equiv 0 \pmod{p}$ and $1 - m_1 \equiv 1 \not\equiv 0 \pmod{p}$. If $p \nmid d$, then the two traces differ by $2d \not\equiv 0 \pmod{p}$ since $p$ is odd, so at least one of $m_1, m_2$ has trace prime to $p$.

For part~(ii), set $\mu_0 = \lfloor q/(8d) \rfloor + 1$ and test $m_1 = 8\mu_0 d$ and $m_2 = 8(\mu_0 + 1)d$. Both satisfy $q < m_j \le q + 16d$ and $8d \mid m_j$. If $p \mid d$, then $1 - m_1 \equiv 1 \pmod{p}$; if $p \nmid d$, the trace difference $8d$ is invertible modulo $p$, so again at least one candidate has $p \nmid (q + 1 - m_j)$. In either regime, $0 \le m - (q + 1) < 16d < s = \sqrt{q}$, whence $(q + 1 - m)^2 < 4q$.

Since $\gcd(q + 1 - m, p) = 1$ and $|q + 1 - m| < 2\sqrt{q}$, Waterhouse \cite[Theorem~4.1]{Waterhouse69} guarantees an ordinary elliptic isogeny class over $k$ of cardinality $m$ and trace $t = q + 1 - m$. Any curve $E/k$ on the floor of this isogeny class has endomorphism ring $\End_k(E) \cong \Z[\pi_q]$, so $E(k) \cong \Z[\pi_q]/(\pi_q - 1)\Z[\pi_q] \cong \Z/m\Z$ is cyclic of order $m$; see also Voloch \cite[Lemma~1]{Voloch88}. As $2 \mid m$, a cyclic group of order $m$ has a unique element of order $2$, giving $\#E[2](k) = 2$.
\end{proof}

Fix a cyclic floor curve $E/k$ from Lemma~\ref{lem:curve-exist}, choose a cyclic generator $G_0 \in E(k)$ of order $m$, and put $Q = (m/d) G_0 \in E(k)$ of order $d$. Form the \'etale subgroup $H = \langle Q \rangle \subseteq E(k)$ and the separable degree-$d$ quotient isogeny $\varphi : E \to E_1 = E/H$ over $k$, with $q$-power Frobenius endomorphisms $\pi_q$ on $E$ and $\pi_1$ on $E_1$. Even when $E_1(k)$ fails to be cyclic in the $4 \mid n$ branch, Lang's theorem identifies the coset quotient $E_1(k)/\varphi(E(k))$ canonically with $H$.

\begin{lemma}[Lang Connecting Isomorphism and Fiber Degree]\label{lem:lang-fiber}
For every $R \in E_1(k)$ and every geometric preimage $U \in E(\overline{k})$ satisfying $\varphi(U) = R$, the difference $\delta(R) = \pi_q(U) - U$ lies in $H$, depends only on $R$, and induces a group isomorphism
\[
  \bar{\delta} : E_1(k)/\varphi(E(k)) \stackrel{\sim}{\longrightarrow} H \cong \Z/d\Z.
\]
Choosing $R_* \in E_1(k)$ with $\delta(R_*) = Q$ and any $P = (\alpha, \beta) \in \varphi^{-1}(R_*)$ yields $P \in E(J)$, $\pi_q(P) = P + Q$, and $[k(\alpha) : k] = d$, so $J = k(\alpha)$.
\end{lemma}

\begin{proof}
Any two preimages of $R \in E_1(k)$ under $\varphi$ differ by a point $h \in H \subseteq E(k)$. Since $\pi_q(h) = h$, we have $\pi_q(U + h) - (U + h) = \pi_q(U) - U$. Applying $\varphi$ gives
\[
  \varphi\bigl(\pi_q(U) - U\bigr) = \pi_1(\varphi(U)) - \varphi(U) = \pi_1(R) - R = O,
\]
so $\delta(R) \in \ker \varphi = H$, and $\delta : E_1(k) \to H$ is a group homomorphism. Its kernel consists of those $R = \varphi(U)$ for which $\pi_q(U) = U$, meaning $U \in E(k)$ and $R \in \varphi(E(k))$. Thus $\bar{\delta} : E_1(k)/\varphi(E(k)) \hookrightarrow H$ is injective. Since $\#E_1(k) = \#E(k) = m$ and $\#\varphi(E(k)) = m/\#(H \cap E(k)) = m/d$, both finite groups have cardinality $d$, proving that $\bar{\delta}$ is an isomorphism.

Pick $R_* \in E_1(k)$ with $\delta(R_*) = Q$ and choose $P \in \varphi^{-1}(R_*)$. By definition, $\pi_q(P) = P + Q$, and induction gives $\pi_q^i(P) = P + i Q$ for every $i \ge 0$. In particular, $\pi_q^d(P) = P + d Q = P$, so $P = (\alpha, \beta)$ is finite ($P \notin H$ since $\pi_q$ fixes $H$ while $Q \ne O$) and belongs to $E(J)$. If $\alpha$ had degree $i < d$ dividing $d$ over $k$, then $\pi_q^i(P) \in \{P, -P\}$. The case $\pi_q^i(P) = P$ gives $i Q = O$, impossible for $0 < i < d$. The case $\pi_q^i(P) = -P$ gives $2P = -i Q \in E(k)$, whence $O = (\pi_q - 1)(2P) = 2(\pi_q(P) - P) = 2Q$, contradicting $\ord(Q) = d \ge 4$. Hence $\alpha$ has exact degree $d$ over $k$ and $J = k(\alpha)$.
\end{proof}

Define the coset index homomorphism $\iota : E_1(k) \to \Z/d\Z$ via $\bar{\delta}(R) = \iota(R) Q$, so $\ker \iota = \varphi(E(k))$ and $\iota(R_*) = 1$. Fix a nonsquare $\eta_0 \in k^\times \setminus (k^\times)^2$ and choose $\sqrt{\eta_0} \in k_2 \setminus k$ with $(\sqrt{\eta_0})^2 = \eta_0$. Over $k_2$, the quadratic twists $E^{\mathrm{tw}}$ and $X = E_1^{\mathrm{tw}}$ embed into $E(k_2)$ and $\Gamma = E_1(k_2)$ as the fixed-point subgroups of the involutions $-\pi_q$ and $\sigma = -\pi_1$:
\[
  T = E^{\mathrm{tw}}(k) = \ker(1 + \pi_q) \subseteq E(k_2), \qquad
  T_1 = X(k) = \ker(1 - \sigma) \subseteq \Gamma,
\]
with $|T| = |T_1| = 2(q + 1) - m$.

When $4 \nmid n$, Lemma~\ref{lem:curve-exist}(i) gives $m \equiv 2 \pmod{4}$. Since $q \equiv 1 \pmod{4}$, we obtain $|T| = |T_1| = 2(q + 1) - m \equiv 2 \pmod{4}$. Thus $T_1$ has a unique point $b$ of order $2$, the subgroup $T_0 = 2 T_1$ has odd order $|T_1|/2$, and $b \notin T_0$. Likewise $T$ has unique $2$-torsion point $Z_0 = (d/2)Q \in T \cap H$, so $\ker(\varphi|_T) = T \cap H = \{O, Z_0\}$ and $\varphi(T) = T_0$. Every $z \in \Omega$ lifts to $U_z \in T \setminus \{O, Z_0\}$ satisfying $\varphi(U_z) \in T_0 \setminus \{O\}$, completing the $4 \nmid n$ branch with $\Omega_* = \Omega_{\mathrm{int}} = \Omega$, $f_{\mathrm{int}} = f_E$, $\varpi = \mathrm{id}$, and $q_0(T) = T - \alpha$.

\subsection{Floor-to-Overorder Ascension on the \texorpdfstring{$2$}{2}-Isogeny Volcano}\label{sec:volcano}

Assume now that $4 \mid n$, so $4 \mid d$ and $8d \mid m$ by Lemma~\ref{lem:curve-exist}(ii). Every odd square satisfies $q = s^2 \equiv 1 \pmod{8}$, forcing
\[
  |T| = |T_1| = 2(q + 1) - m \equiv 4 \pmod{8}.
\]
We prove that quotienting our cyclic floor curve $E$ by \emph{any} rational cyclic subgroup of even order dividing $m/2$ ascends off the floor of the $2$-isogeny volcano into an overorder containing $(\pi' - 1)/2$ and splits the rational $2$-torsion on both the quotient and its quadratic twist.

\begin{lemma}[Floor-to-Overorder Ascension on the $2$-Isogeny Volcano]\label{lem:ascension}
Let $E/k$ be an ordinary elliptic curve of cardinality $m$ divisible by $8$ satisfying $\#E[2](k) = 2$. Let $C \subseteq E(k)$ be any cyclic subgroup of even order $c$ dividing $m/2$, and let $\psi : E \to E' = E/C$ be the separable quotient isogeny over $k$ with $q$-power Frobenius $\pi'$ on $E'$. Then
\begin{equation}\label{eq:half-frob}
  \frac{\pi' - 1}{2} \in \End(E').
\end{equation}
Consequently $\#E'[2](k) = 4$, $\#(E')^{\mathrm{tw}}[2](k) = 4$, and $(E')^{\mathrm{tw}}(k) \cong (\Z/2\Z)^2 \times T'_{\mathrm{odd}}$ where $T'_{\mathrm{odd}} = 2\,(E')^{\mathrm{tw}}(k)$ has odd order $(2(q + 1) - m)/4$.
\end{lemma}

\begin{proof}
Write the Frobenius trace of $E$ as $t = q + 1 - m$. Since $q \equiv 1 \pmod{8}$ and $8 \mid m$, we have $t = 2 t_1$ with $t_1$ odd. By Deuring's lifting theorem, lift $(E, \pi_q)$ to a complex elliptic curve $\mathbb{C}/\Lambda$ with $\Lambda \subset \Q(\pi_q)$ preserved by $\pi_q$, where $\pi_q^2 - 2 t_1 \pi_q + q = 0$ and $\bar{\pi}_q = 2 t_1 - \pi_q$. Inside $\frac{1}{2}\Z[\pi_q]$, consider $\eta = (\pi_q - 1)/2$; it satisfies the monic integer equation $\eta^2 - (t_1 - 1)\eta + m/4 = 0$, whereas $\pi_q/2$ has rational norm $q/4 \notin \Z$, so $\Z_{(2)}[\eta]$ is the unique minimal overorder of $\Z_{(2)}[\pi_q]$ at the prime $2$.

Since $\#E[2](k) = |\ker(\pi_q - 1) \cap (\frac{1}{2}\Lambda/\Lambda)| = 2$, multiplication by $\eta$ does not preserve $\Lambda$, so localizing at $2$ and scaling inside $\Q(\pi_q)^\times$ gives $\Lambda_{(2)} = \Z_{(2)}[\pi_q]$. Write $2^w \parallel m$ and $2^v \parallel c$, where $2 \mid c$ and $2c \mid m$ give $1 \le v \le w - 1$. Under $\Lambda_{(2)}/(\pi_q - 1)\Lambda_{(2)} \cong \Z/2^w\Z$, the $2$-primary rational torsion $\ker(\pi_q - 1) \cap (2^{-w}\Lambda_{(2)}/\Lambda_{(2)}) \cong \Z/2^w\Z$ is cyclic and therefore contains a unique subgroup of order $2^v$. Observing that $(\pi_q - 1)(\bar{\pi}_q - 1) = m$ gives $(\pi_q - 1)\frac{\bar{\pi}_q - 1}{2^v} = \frac{m}{2^v} \in 2\Z \subset \Lambda_{(2)}$ while $\bar{\pi}_q - 1 = (2t_1 - 1) - \pi_q$ is primitive in $\Lambda_{(2)}$, this subgroup is generated by $\frac{\bar{\pi}_q - 1}{2^v} \bmod \Lambda_{(2)}$. Thus the $2$-localization of the quotient lattice $\Lambda' \supset \Lambda$ representing $E' = E/C$ is
\[
  \Lambda'_{(2)} = \Z_{(2)} \cdot 1 + \Z_{(2)} \cdot \pi_q + \Z_{(2)} \cdot \frac{\bar{\pi}_q - 1}{2^v}.
\]
Multiply each generator of $\Lambda'_{(2)}$ by $\eta = (\pi_q - 1)/2$:
\begin{align*}
  \eta \cdot 1 &= (t_1 - 1) - 2^{v-1} \cdot \frac{\bar{\pi}_q - 1}{2^v} \in \Lambda'_{(2)},\\
  \eta \cdot \pi_q &= t_1 \pi_q - \frac{q + 1}{2} - \eta \cdot 1 \in \Lambda'_{(2)},\\
  \eta \cdot \frac{\bar{\pi}_q - 1}{2^v} &= \frac{m}{2^{v+1}} \in \Z \subset \Lambda'_{(2)},
\end{align*}
where $v \ge 1$, $2 \mid (q + 1)$, and $2^{v+1} \mid 2c \mid m$. Hence $\eta \Lambda'_{(2)} \subseteq \Lambda'_{(2)}$. At every odd prime $\ell \ne 2$, $1/2 \in \Z_{(\ell)}$ gives $\eta \Lambda'_{(\ell)} \subseteq \Lambda'_{(\ell)}$ automatically. Local-global inclusion of lattices yields $\eta \Lambda' \subseteq \Lambda'$, proving \eqref{eq:half-frob}.

From \eqref{eq:half-frob}, $\pi' - 1 = 2 \cdot \frac{\pi' - 1}{2}$ annihilates $E'[2](\overline{k})$, so $\#E'[2](k) = 4$. On the quadratic twist $(E')^{\mathrm{tw}}$ with Frobenius $-\pi'$, we have $-\pi' - 1 = -2\bigl(\frac{\pi' - 1}{2} + 1\bigr)$, which likewise annihilates $(E')^{\mathrm{tw}}[2](\overline{k})$ and gives $\#(E')^{\mathrm{tw}}[2](k) = 4$. Since $|(E')^{\mathrm{tw}}(k)| = 2(q + 1) - m \equiv 4 \pmod{8}$, its $2$-Sylow subgroup has order $4$ and coincides with $(E')^{\mathrm{tw}}[2](k) \cong (\Z/2\Z)^2$, leaving an odd-order quotient $T'_{\mathrm{odd}} = 2\,(E')^{\mathrm{tw}}(k)$.
\end{proof}

\subsection{Dual \texorpdfstring{$2$}{2}-Isogeny Pullback and Denominator Cancellation}\label{sec:dual-pullback}

Applying Lemma~\ref{lem:ascension} first to $C = H$ ($c = d$, where $2d \mid 8d \mid m$) gives $T_1 = X(k) \cong (\Z/2\Z)^2 \times T_0$ with $|T_0| = |T_1|/4$ odd, and every nonzero $b \in T_1[2] \setminus \{O\}$ satisfies $b \notin T_0$. Meanwhile, on $E$ itself, $\#T[2] = \#E[2](k) = 2$ while $|T| \equiv 4 \pmod{8}$, so $T \cong (\Z/4\Z) \times T_{\mathrm{odd}}$ has cyclic $2$-Sylow subgroup of order $4$. Its unique index-$2$ subgroup $2T$ contains the unique rational $2$-torsion point $Z_0 = (x_0, 0) \in H \cap T$. Since $\ker(\varphi|_{2T}) = 2T \cap H = \{O, Z_0\}$ has order $2$ and $|2T|/2 = |T|/4 = |T_0|$, we obtain
\begin{equation}\label{eq:half-image}
  \varphi(2T) = T_0, \qquad \varphi(W) \in T_0 \setminus \{O\} \quad \bigl(W \in 2T \setminus \{O, Z_0\}\bigr).
\end{equation}
Thus the raw sample locus covered by $T_0 \setminus \{O\}$ when $4 \mid n$ is the $2$-descent half-set
\[
  \Omega_+ = x\bigl(2T \setminus \{O, Z_0\}\bigr) \subset \Omega, \qquad |\Omega_+| = |T_0| - 1.
\]
We now pull $\Omega_+$ back onto the full cubic nonresidue set of $\widetilde{E} = E/\langle Z_0 \rangle$ via the dual $2$-isogeny $\hat{\psi}_0 : \widetilde{E} \to E$.

\begin{proposition}[Dual $2$-Isogeny Pullback and Denominator Cancellation]\label{prop:dual-pullback}
Assume $4 \mid n$. Let $\psi_0 : E \to \widetilde{E} = E/\langle Z_0 \rangle$ be the separable $2$-isogeny with kernel $\{O, Z_0\}$, let $\hat{\psi}_0 : \widetilde{E} \to E$ be its dual $2$-isogeny over $k$, write $\widetilde{E} : y^2 = f_{\widetilde{E}}(\tilde{t})$ as a monic cubic over $k$, and define
\[
  \widetilde{\Omega} = \bigl\{\tilde{t} \in k : f_{\widetilde{E}}(\tilde{t})^{(q-1)/2} = -1\bigr\}.
\]
Let $(\tilde{t}_0, 0) \in \widetilde{E}[2](k)$ generate $\ker \hat{\psi}_0$, so the horizontal coordinate map of $\hat{\psi}_0$ has V\'elu's form
\begin{equation}\label{eq:velu-dual}
  z(\tilde{t}) = \frac{P_2(\tilde{t})}{\tilde{t} - \tilde{t}_0}, \qquad
  P_2(T) = p_2 T^2 + p_1 T + p_0 \in k[T], \quad p_2 \in k^\times, \quad P_2(\tilde{t}_0) \ne 0.
\end{equation}
Then:
\begin{enumerate}[label=(\roman*)]
\item The curve $\widetilde{E}$ is ordinary with $\#\widetilde{E}[2](k) = 4$, and $\tilde{t} \mapsto z(\tilde{t})$ maps $\widetilde{\Omega}$ two-to-one onto $\Omega_+$ with $\tilde{t} - \tilde{t}_0 \in k^\times$ for all $\tilde{t} \in \widetilde{\Omega}$.
\item The monic quadratic polynomial
\begin{equation}\label{eq:Q0-def}
  Q_0(T) = T^2 + \frac{p_1 - \alpha}{p_2} T + \frac{p_0 + \alpha \tilde{t}_0}{p_2} \in J[T]
\end{equation}
satisfies all hypotheses of Theorem~\ref{thm:kummer-two} with $r_0 = 2$ on $(f_{\widetilde{E}}, \widetilde{\Omega})$.
\item For every integer $a \ge 0$ and every base point $\tilde{t}_* \in \widetilde{\Omega}$ with $z_0 = z(\tilde{t}_*) \in \Omega_+$, one has $(q - 1) \mid ((N/L)a)$ and
\begin{equation}\label{eq:denom-cancel}
  \left(\frac{\alpha - z(\tilde{t})}{\alpha - z_0}\right)^{(N/L)a}
  = \left(\frac{Q_0(\tilde{t})}{Q_0(\tilde{t}_*)}\right)^{(N/L)a}
  \qquad (\tilde{t} \in \widetilde{\Omega}).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Isogenous elliptic curves over $k$ have equal point counts, so $\widetilde{E}$ is ordinary of cardinality $m$. Applying Lemma~\ref{lem:ascension} to $C = \langle Z_0 \rangle$ ($c = 2$, $2c = 4 \mid m$) gives $\#\widetilde{E}[2](k) = 4$ and $\widetilde{E}^{\mathrm{tw}}(k) \cong (\Z/2\Z)^2 \times \widetilde{T}_{\mathrm{odd}}$. All three roots of $f_{\widetilde{E}}$ therefore lie in $k$ (in particular $\tilde{t} \ne \tilde{t}_0$ on $\widetilde{\Omega}$), and the horizontal coordinates of $\widetilde{E}^{\mathrm{tw}}(k) \setminus \widetilde{E}^{\mathrm{tw}}[2](k)$ are precisely $\widetilde{\Omega}$. On twists, $\hat{\psi}_0 : \widetilde{E}^{\mathrm{tw}}(k) \to T$ has kernel $\{O, (\tilde{t}_0, 0)\}$ of order $2$, so its image has index $2$ in $T \cong (\Z/4\Z) \times T_{\mathrm{odd}}$ and equals the unique index-$2$ subgroup $2T$. Here $\hat{\psi}_0(\widetilde{U}) \in \{O, Z_0\} = \ker \psi_0$ holds if and only if $2\widetilde{U} = \psi_0(\hat{\psi}_0(\widetilde{U})) = O$, which means $\widetilde{U} \in \widetilde{E}^{\mathrm{tw}}[2](k)$. Removing $\widetilde{E}^{\mathrm{tw}}[2](k)$ and quotienting by $\pm 1$ shows that $z(\tilde{t})$ maps $\widetilde{\Omega}$ two-to-one onto $\Omega_+$, proving~(i).

For~(ii), write $Q_i = Q_0^{(q^i)}$ for $0 \le i < d$. Note that $Q_i(\xi) = 0$ holds if and only if $\xi \ne \tilde{t}_0$ and $z(\xi) = \alpha^{q^i}$. The two branch values $v \in \overline{k}$ of the degree-$2$ rational function $z(T) \in k(T)$ satisfy the quadratic discriminant equation $\disc_T\bigl(P_2(T) - v(T - \tilde{t}_0)\bigr) = 0$ over $k$ and thus have degree at most $2$ over $k$. Since $[k(\alpha^{q^i}) : k] = d \ge 4 > 2$ by Lemma~\ref{lem:lang-fiber}, $\alpha^{q^i}$ is never a branch value of $z(T)$, making each $Q_i$ separable. Distinct conjugates $\alpha^{q^i} \ne \alpha^{q^j}$ force $z(\xi)$ to take distinct values, so $Q_0, \dots, Q_{d-1}$ have no common roots. Likewise any root $\xi$ of $Q_i$ satisfies $[k(\xi) : k] \ge \frac{1}{2}[k(\alpha^{q^i}) : k] = d/2 \ge 2$, whereas $0$ and the three roots of $f_{\widetilde{E}}$ lie in $k$; hence $Q_i(0) \ne 0$, $\gcd(Q_i, f_{\widetilde{E}}) = 1$, and $Q_0(\tilde{t}) \ne 0$ for all $\tilde{t} \in \widetilde{\Omega}$.

For~(iii), observe that $(q - 1) \mid (q^d - 1) = N$ while $\gcd(L, q - 1) = 1$ (since $q - 1 < 2q$). Hence $(q - 1) \mid (N/L) \mid ((N/L)a)$. Direct algebra from \eqref{eq:velu-dual} and \eqref{eq:Q0-def} gives
\[
  \alpha - z(\tilde{t}) = \frac{-p_2}{\tilde{t} - \tilde{t}_0}\, Q_0(\tilde{t}),
\]
and dividing at $\tilde{t}$ and $\tilde{t}_*$ yields
\[
  \frac{\alpha - z(\tilde{t})}{\alpha - z_0}
  = \frac{\tilde{t}_* - \tilde{t}_0}{\tilde{t} - \tilde{t}_0} \cdot \frac{Q_0(\tilde{t})}{Q_0(\tilde{t}_*)}.
\]
Since $(\tilde{t}_* - \tilde{t}_0)/(\tilde{t} - \tilde{t}_0) \in k^\times$ has multiplicative order dividing $q - 1$, raising both sides to $(N/L)a$ annihilates the rational prefactor and proves \eqref{eq:denom-cancel}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:curve-pkg}]
Select $E/k$ by Lemma~\ref{lem:curve-exist} and $(Q, \varphi, R_*, P = (\alpha, \beta))$ by Lemma~\ref{lem:lang-fiber}. When $4 \nmid n$, set $\Omega_* = \Omega_{\mathrm{int}} = \Omega$, $f_{\mathrm{int}} = f_E$, $\varpi = \mathrm{id}$, and $q_0(T) = T - \alpha$; observe that $(z - \alpha)/(z_0 - \alpha) = (\alpha - z)/(\alpha - z_0)$ already matches \eqref{eq:unified-pullback-power} prior to exponentiation, and $[k(\alpha^{q^i}) : k] = d \ge 6 > 3$ ensures pairwise coprimality, $q_i(0) \ne 0$, and coprimality with $f_E$. When $4 \mid n$, Lemma~\ref{lem:ascension} and Proposition~\ref{prop:dual-pullback} supply $\Omega_* = \Omega_+$, $f_{\mathrm{int}} = f_{\widetilde{E}}$, $\Omega_{\mathrm{int}} = \widetilde{\Omega}$, $\varpi(\tilde{t}) = z(\tilde{t})$, and $q_0 = Q_0$, satisfying assertions~(i)--(iii).
\end{proof}

\section{Elliptic Quartic Circles and Secant Gram Symmetry}\label{sec:quartic}

Fix the curve package $(E, E_1, \varphi, R_*, P = (\alpha, \beta), X = E_1^{\mathrm{tw}}, T_0 = 2T_1, b \in T_1[2] \setminus T_0, \Omega_*)$ from Theorem~\ref{thm:curve-pkg}. In this section we assemble the bidegree-$(2,2)$ elliptic-quartic linear system over $R = \Z/L\Z$ and prove that its projection onto $T_0 \setminus \{O\}$ is a free rank-one $R$-module generated by the true discrete logarithm table on $\Omega_*$, without factoring $L$.

\begin{theorem}[Scaled Logarithm Table Construction Modulo $L$]\label{thm:table-odd}
Assume $L > 1$ and fix any base coordinate $z_0 \in \Omega_*$. In deterministic time $\widetilde{O}(q^6 (n \log p)^2)$ and working space $\widetilde{O}(q^4 (n \log p))$, one can compute an indexed table $b_z \in R$ ($z \in \Omega_*$) such that for every surjective group homomorphism $\Lambda : J^\times \to R$, there exists a unit $\kappa \in R^\times$ satisfying
\begin{equation}\label{eq:table-claim}
  b_z = \kappa\, \Lambda\left(\frac{\alpha - z}{\alpha - z_0}\right) \qquad (z \in \Omega_*).
\end{equation}
\end{theorem}

\subsection{Segre Quartic Embedding, Hermitian Circles, and the True Solution}\label{sec:circles-odd}

Recall that $\sigma = -\pi_1$ acts as an involution on $\Gamma = E_1(k_2)$ with fixed subgroup $\ker(1 - \sigma) = T_1$ and anti-fixed subgroup $\ker(1 + \sigma) = G = E_1(k)$. Since $2 \nmid |T_0|$ while $|\Gamma| = |G|\,|T_1| = m(2(q + 1) - m)$, observe that $(1 - \sigma)\Gamma \subseteq G$ and $(1 + \sigma)\Gamma = T_1$ (by counting $|\ker(1 + \sigma)| = |G| = |\Gamma|/|T_1|$). For every $U \in \Gamma$, we have $U - \sigma U \in G$, allowing us to define $j(U) = \iota(U - \sigma U) \in \Z/d\Z$. Pick $\omega \in \Gamma$ satisfying $\omega + \sigma\omega = b$, and put $c_b = \omega - \sigma\omega \in G$.

On the untwisted plane cubic $E_1/k$, let $F_b : E_1 \to \Pj^1$ denote the $k$-rational degree-$2$ morphism associated with the complete linear system $|[O] + [R_* - c_b]|$ of degree-$2$ divisors summing to $R_* - c_b$. Setting $U = t - \omega$, define
\begin{equation}\label{eq:quartic-embed}
  \jmath(t) = \bigl(f_+(t), f_-(t)\bigr) = \bigl(F_b(U), F_b(U + R_*)\bigr) \in \cQ = \Pj^1 \times \Pj^1 \subset \Pj^3.
\end{equation}
On $\Gamma$, the two degree-$2$ pencils $f_+$ and $f_-$ have fiber sums $b + R_*$ and $b - R_*$. These sums are distinct in $\Gamma$ since $\iota(2R_*) = 2 \not\equiv 0 \pmod{d}$ for $d \ge 4$ implies $2R_* \ne O$. By Riemann--Roch on genus-one curves, $\jmath$ embeds $X$ into $\cQ$ as a smooth bidegree-$(2,2)$ elliptic quartic curve equipped with the twisted $k$-rational structure $(x, y) \mapsto (y^q, x^q)$ satisfying $f_+(\sigma t) = f_-(t)^q$. Thus $\cQ(k)$ identifies with $\cP = \Pj^1(k_2)$ via $x \mapsto (x, x^q)$, partitioned into the $|T_1|$ boundary points $z_t = f_+(t)$ ($t \in T_1$) and the $q^2 + 1 - |T_1|$ interior points $\cP \setminus \{z_t : t \in T_1\}$. Notice that $z_t \ne \infty$ cannot fail the disjointness of boundary labels: if $f_+(t) = f_+(t')$ for $t, t' \in T_1$, then either $t' = t$, or $t + t' = b + R_*$ where applying $1 - \sigma$ gives $0 = 2R_*$, impossible.

Put $\rho = q + 1$, let $\cN = \{t \in \Gamma : t + \sigma t = b\}$ (of cardinality $|\cN| = m$), and let $\cD$ be the set of $\rho$ $k$-rational degree-$2$ divisors $v(t) = [t] + [b - t]$ on $X$ summing to $b$ ($|T_1|/2$ pairs of distinct points of $T_1$ together with $m/2$ conjugate pairs $\{t, \sigma t\}$ for $t \in \cN$, totaling $(2(q + 1) - m)/2 + m/2 = q + 1$; no divisor in $\cD$ has a repeated point since $b \notin 2T_1 = T_0$). Introduce homogeneous variables $d_a \in R$ ($a \in T_1$, with $d_{-a} = d_a$) and $p_b(x) \in R$ ($x \in \cP$), put $\theta_b(t) = u^{-j(t)} d_{b - t - \sigma t}$, and impose over $R$ the linear system
\begin{align}
  p_b(f_+(t)) &= \theta_b(t) + \theta_b(b + R_* - t) \qquad (t \in \Gamma),\label{eq:odd-fiber}\\
  \sum_{x \in \cP} n_x p_b(x) &= \sum_{t \in C'} \theta_b(t) \qquad \bigl(r \in T_0 \setminus \{O\},\ D, E' \in \cD,\ C' = \tau_{-r} D + \tau_r E'\bigr),\label{eq:odd-circle}
\end{align}
where the unique $k$-rational plane $H_r(D, E') \subset \Pj^3$ cutting out the degree-$4$ divisor $C'$ of sum $2b$ on $\jmath(X)$ restricts on $\cQ(k) \cong \Pj^1(k_2)$ to a nonzero Hermitian circle equation
\[
  e X_1^{q+1} + \lambda X_1 + \lambda^q X_1^q + f = 0 \qquad (e, f \in k,\ \lambda \in k_2).
\]
Every such nonzero Hermitian polynomial splits completely over $k_2$ in odd characteristic (with root weight $q + 1 - \deg$ at $\infty \in \Pj^1(k_2)$, totaling $\sum_{x \in \cP} n_x = q + 1$): when $e = 0$ and $\lambda \ne 0$, $\Tr_{k_2/k}(\lambda X_1) = -f$ has $q$ distinct simple roots in $k_2$ plus weight $1$ at $\infty$; when $e = \lambda = 0$ and $f \ne 0$, it has weight $q + 1$ at $\infty$; and when $e \ne 0$, completing the norm $(e X_1 + \lambda^q)^{q+1} = \lambda^{q+1} - e f \in k$ has $q + 1$ distinct roots in $k_2$ if $\lambda^{q+1} \ne e f$ (by surjectivity of $\N_{k_2/k} : k_2^\times \to k^\times$) and a single root of multiplicity $q + 1$ if $\lambda^{q+1} = e f$.

\begin{lemma}[Existence of the True Logarithm Solution]\label{lem:true-sol}
For every surjective group homomorphism $\Lambda : J^\times \to R$, there exists a solution $(d^*, p_b^*)$ of \eqref{eq:odd-fiber}--\eqref{eq:odd-circle} over $R$ such that for every finite non-$2$-torsion twist point $U_0 \in T \setminus \{O, Z_0\}$,
\begin{equation}\label{eq:odd-true-val}
  2 u^{-1}\bigl(d^*_{\varphi(U_0)} - d^*_O\bigr) = \Lambda\bigl(\alpha - x(U_0)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Note first that $\Lambda : J^\times \to R$ annihilates $k^\times$, since $q - 1 < 2q$ belongs to $R^\times$. We construct a Frobenius-invariant divisor weight $w_E : E(k_4) \to R$ following \cite[Lemma~4.1]{ZhangBinary26}. For every $U \in E(k_4)$, the degree-zero divisor $\sum_{i=0}^3 [\pi_q^i U] - 4[O]$ is defined over $k$, so its group sum lies in $E(k)$ of order $m$ and the multiple
\[
  m \left(\sum_{i=0}^3 [\pi_q^i U] - 4[O]\right)
\]
is principal over $k$, cut out by a rational function $f_U \in k(E)^\times$ unique up to $k^\times$. Since $[k(\alpha) : k] = d \ge 6 > 4$, the Lang fiber point $P = (\alpha, \beta) \in E(J)$ never lies in $E(k_4)$, so $f_U(P) \in J^\times$ is finite and nonzero. As $4, m \in R^\times$ and $\Lambda(k^\times) = 0$, setting $w^0(U) = (4m)^{-1} \Lambda(f_U(P)) \in R$ gives $w^0(\pi_q U) = w^0(U)$ and $\Lambda(h(P)) = \sum_{U \in E(k_4)} \ord_U(h) w^0(U)$ for every $h \in k(E)^\times$ supported on $E(k_4)$. Comparing $\Div(f_U(\,\cdot + Q)) = \Div(f_{U - Q}/f_{-Q})$ at $P$ and using $f_U(P + Q) = f_U(\pi_q P) = f_U(P)^q$ yields $w^0(U - Q) - w^0(-Q) = q w^0(U)$, so shifting by the constant $w^0(-Q)/(q - 1) \in R$ defines $w_E(U) = w^0(U) + w^0(-Q)/(q - 1)$ satisfying
\begin{equation}\label{eq:wE-props}
  w_E(\pi_q U) = w_E(U), \qquad w_E(U + Q) = q^{-1} w_E(U), \qquad
  \Lambda(h(P)) = \sum_{U \in E(k_4)} \ord_U(h)\, w_E(U)
\end{equation}
for every $h \in k(E)^\times$ supported on $E(k_4)$.

Since $\ker \varphi = H \subseteq \ker(\pi_q - 1)$, we have $\pi_q - 1 = \nu \circ \varphi$ for a separable isogeny $\nu : E_1 \to E$ over $k$ satisfying $\varphi \circ \nu = \pi_1 - 1$, $\ker \nu = K = \varphi(E(k))$, and $\nu(V) = \iota(V) Q$ for all $V \in G = E_1(k)$. Put $w(Y) = w_E(\nu(Y))$ on $E_1(k_4)$, so $w(\pi_1 Y) = w(Y)$ and $w(Y + V) = q^{-\iota(V)} w(Y)$ for $V \in G$. For any $g_1 \in k(E_1)^\times$ supported on $E_1(k_4)$, the pushforward $\nu_* \Div(g_1)$ is a $k$-rational degree-zero divisor of sum $O$ on $E$, hence equals $\Div(h)$ for some $h \in k(E)^\times$ with $h \circ \nu = c \prod_{V \in K} g_1(\,\cdot + V)$ ($c \in k^\times$). Applying \eqref{eq:wE-props} to $h$ gives
\begin{equation}\label{eq:norm-eval}
  \sum_{Y \in E_1(k_4)} \ord_Y(g_1)\, w(Y) = \Lambda\left(\prod_{\nu(Y_*) = P} g_1(Y_*)\right),
\end{equation}
where every $Y_*$ in $\nu^{-1}(P)$ satisfies $\pi_1(Y_*) - Y_* = \varphi(P) = R_*$ and therefore has degree at least $\ord(R_*) \ge d > 4$ over $k$.

For each $a \in T_1$, choose $V \in \Gamma$ with $\pi_1 V - V = a$ (equivalently $-(1 + \sigma)V = a$, surjective onto $T_1$) and define
\[
  d^*_a = u^{1 + j(V)} w(V) \in R.
\]
Shifting $V$ by $V_0 \in G = \ker(\pi_1 - 1)$ adds $2\iota(V_0)$ to $j(V)$ and multiplies $w(V)$ by $q^{-\iota(V_0)} = u^{-2\iota(V_0)}$, so $d^*_a$ is independent of the preimage $V$, and replacing $V$ by $\pi_1 V$ gives $d^*_{-a} = d^*_a$. For $t \in \Gamma$ and $U = t - \omega$, we have $\pi_1 U - U = b - t - \sigma t$ and $j(U) = j(t) - \iota(c_b)$, whence $\theta^*_b(t) = u^{1 - \iota(c_b)} w(t - \omega)$. For every $x \in \cP = \Pj^1(k_2)$, define $p_b^*(x) = \sum_{F_b(U) = x} u^{1 - \iota(c_b)} w(U)$ counted with multiplicity (both points of $F_b^{-1}(x)$ lie in $E_1(k_4)$ since $\deg F_b = 2$), which satisfies \eqref{eq:odd-fiber} identically.

To check \eqref{eq:odd-circle} on a plane $H_r(D, E')$ with bilinear form $B$, observe that $B(F_b(U), F_b(U)^q)$ and $B(F_b(U), F_b(U + R_*))$ agree at every $Y_* \in \nu^{-1}(P)$ since $F_b(Y_*)^q = F_b(\pi_1 Y_*) = F_b(Y_* + R_*)$, and the same holds after conjugating coefficients over $k_2/k$. Multiplying each expression by its $k_2/k$-coefficient conjugate produces two $k$-rational functions on $E_1$ with identical values on $\nu^{-1}(P)$ whose divisors before conjugation are $\sum_{x \in \cP} n_x F_b^*[x] - (q + 1) Z_\infty$ and $\tau_{-\omega} C' - Z_\infty - \tau_{-R_*} Z_\infty$, where $Z_\infty$ is the pole divisor of $F_b$. Since $w(\tau_{-R_*} Z_\infty) = q w(Z_\infty)$, the pole weights $(q + 1) w(Z_\infty)$ match on both sides; applying \eqref{eq:norm-eval}, dividing by $2 \in R^\times$, and multiplying by $u^{1 - \iota(c_b)}$ yields \eqref{eq:odd-circle}.

Finally, let $U_0 \in T \setminus \{O, Z_0\}$ and pick $V \in E_1(\overline{k})$ with $\nu(V) = U_0$. Then $\pi_1 V - V = \varphi(U_0) \in T_1$ gives $\pi_1^2 V = V$ (so $V \in \Gamma$), while $\nu(V + \pi_1 V) = U_0 + \pi_q U_0 = O$ places $V - \sigma V = V + \pi_1 V$ in $\ker \nu = K$, giving $j(V) = 0$ and $d^*_{\varphi(U_0)} = u w_E(U_0)$. Similarly $d^*_O = u w_E(O)$. Since $-U_0 = \pi_q U_0$ gives $w_E(-U_0) = w_E(U_0)$, applying \eqref{eq:wE-props} to $x - x(U_0) \in k(E)^\times$ of divisor $[U_0] + [-U_0] - 2[O]$ yields $2 u^{-1}(d^*_{\varphi(U_0)} - d^*_O) = 2(w_E(U_0) - w_E(O)) = \Lambda(\alpha - x(U_0))$.
\end{proof}

\subsection{Boundary Elimination, Row Orthogonality, and Character Norm Modulo \texorpdfstring{$L^2$}{L\texttwosuperior}}\label{sec:boundary-orth}

Evaluating \eqref{eq:odd-fiber} at $t \in T_1$ (where $j(t) = 0$ and $j(b + R_* - t) = 2$) expresses every boundary variable in terms of the scalars $d$:
\begin{equation}\label{eq:boundary-elim}
  p_b(z_t) = (1 + q^{-1}) d_{b - 2t} = \frac{\rho}{q}\, d_{b - 2t} \qquad (t \in T_1).
\end{equation}
On the $\rho^2$-row grid $\cD \times \cD$, define the $m$ special tangent-plane pairs
\[
  \cS = \bigl\{(v(t), v(t - R_*)) : t \in \cN\bigr\}.
\]
As in \cite[Lemma~5.2]{ZhangBinary26} (whose proof uses only $2 R_* \ne O$ and $b + R_* \notin T_1$, holding verbatim in every characteristic), $H_r(D, E')$ is tangent to $\cQ$ if and only if $(D, E') \in \cS$: for $t \in \cN$, grouping the four quartic intersections $\tau_{-r} v(t) + \tau_r v(t - R_*)$ into $\{t - r,\, b + R_* - t + r\}$ and $\{b - t - r,\, t - R_* + r\}$ exhibits the two $k_2/k$-conjugate rulings meeting at the rational interior tangency point $P_r(t) = (f_+(t - r), f_-(b - t - r)) \in \cQ(k)$; conversely, any $k$-rational tangent plane cuts out two conjugate rulings whose quartic section cannot contain a point of $T_1$ (otherwise it would lie on both rulings, belong to both distinct-point divisors $\tau_{-r} D$ and $\tau_r E'$, and force all four points into $T_1$, contradicting fiber sum $b + R_* \notin T_1$), so $\tau_{-r} D = \{t - r, b - t - r\}$ for some $t \in \cN$ and the ruling sums force $E' = v(t - R_*)$. Over the lifted ring $\widehat{R} = \Z/L^2\Z$, equip $\cD \times \cD$ with the invertible diagonal weight matrix
\[
  W_{D, E'} = 1 + q\bigl[(D, E') \in \cS\bigr] \in \widehat{R}^\times.
\]
Using the lifted root $\widehat{u} \in \widehat{R}^\times$ of Lemma~\ref{lem:extra-odd}, set $\chi(t) = \widehat{u}^{-j(t)}$ and $z_* = \widehat{u}^2$, and define on $\cD$ and $\cD \times \cD$:
\[
  h_0(D) = \sum_{\substack{t \in \cN \\ v(t) = D}} \chi(t) \in \widehat{R}, \qquad
  \Psi(D, E') = \frac{h_0(D) + h_0(E')}{W_{D, E'}} \in \widehat{R}.
\]
For each $r \in T_0 \setminus \{O\}$, define the $\rho^2 \times |\cP|$ incidence matrix $M_r$ over $\widehat{R}$ by setting $M_r(D, E'; x) = [x \in H_r(D, E')]$ at every interior point $x \in \cP$ (equal to $1$ solely at $x = P_r(t)$ on tangent rows $(v(t), v(t - R_*)) \in \cS$, and $0$ at all boundary columns on tangent rows), and on non-tangent rows at each boundary point $z_t$ ($t \in T_1$):
\begin{equation}\label{eq:boundary-col}
  M_r(D, E'; z_t) = \frac{I + J'}{\rho} - I J', \qquad
  I = [D = v(t + r)], \quad J' = [E' = v(t - r)].
\end{equation}

\begin{lemma}[Reduced Matrix System, Orthogonality, and Norm]\label{lem:orth-norm}
Every solution $(d, p_b)$ of \eqref{eq:odd-fiber}--\eqref{eq:odd-circle} over $R$ satisfies
\begin{equation}\label{eq:reduced-Mr}
  M_r p_b = d_{2r} \Psi \qquad \text{over } R \quad (r \in T_0 \setminus \{O\}).
\end{equation}
Over the lifted ring $\widehat{R} = \Z/L^2\Z$, every $r \in T_0 \setminus \{O\}$ also satisfies
\begin{equation}\label{eq:orth-and-norm}
  M_r^{\mathsf{T}} W \Psi = 0, \qquad
  \Psi^{\mathsf{T}} W \Psi = \frac{2m}{\rho}(q - z_*)(q - z_*^{-1}) \in L \widehat{R}^\times.
\end{equation}
\end{lemma}

\begin{proof}
On a non-tangent row $(D, E')$, a boundary point $z_t$ ($t \in T_1$) has circle multiplicity $I + J' - I J'$ on the left of \eqref{eq:odd-circle}, while $t$ appears with multiplicity $I + J'$ in $C' = \tau_{-r} D + \tau_r E'$, contributing $(I + J') d_{b - 2t} = (I + J') \frac{q}{\rho} p_b(z_t)$ on the right by \eqref{eq:boundary-elim}. Moving this term to the left yields $(I + J' - I J' - \frac{q}{\rho}(I + J')) p_b(z_t) = (\frac{I + J'}{\rho} - I J') p_b(z_t)$. Meanwhile, every conjugate-pair divisor $D = v(t)$ ($t \in \cN$) contributes $\theta_b(t - r) + \theta_b(\sigma t - r) = d_{2r} h_0(D)$ (since $j(t - r) = j(t)$ and $b - (t - r) - \sigma(t - r) = 2r$), and similarly $\tau_r E'$ contributes $d_{-2r} h_0(E') = d_{2r} h_0(E')$. On a tangent row $(D, E') \in \cS$, no boundary point occurs and the unique root $P_r(t)$ has circle multiplicity $q + 1 = \rho = W_{D, E'}$; dividing that row by $\rho \in R^\times$ proves \eqref{eq:reduced-Mr}.

Over $\widehat{R}$, note that $\chi(\sigma t) = \chi(t)^{-1}$ and $\chi(t - R_*) = z_* \chi(t)$ since $j(t - R_*) = j(t) - 2$. Modulo $L$, $z_* \equiv s^2 = q \pmod{L}$, so $1 - z_* \equiv -(q - 1) \in R^\times$ and $1 - z_*^2 \equiv -(q - 1)(q + 1) \in R^\times$, making $1 - z_*^{\pm 1}$ and $1 - z_*^{\pm 2}$ units in $\widehat{R}^\times$. Since translation by $-R_*$ permutes $\cN$ and multiplies $\sum_{t \in \cN} \chi(t)^i$ by $z_*^i$, we obtain
\[
  \sum_{t \in \cN} \chi(t)^i = 0 \qquad \text{in } \widehat{R} \quad (i \in \{\pm 1, \pm 2\}).
\]
Summing $h_0(D)$ across $D \in \cD$ gives $\sum_{D \in \cD} h_0(D) = 0$, whereas $\sum_{D \in \cD} h_0(D)^2 = \frac{1}{2}\sum_{t \in \cN} \bigl(\chi(t) + \chi(t)^{-1}\bigr)^2 = m$. For each interior column $x \in \cP$, the incidence block $M_r(\cdot, \cdot; x)$ is the graph of a projectivity on $\cD \cong \Pj^1(k)$, giving every row sum and column sum equal to $1$; for each boundary column $z_t$, \eqref{eq:boundary-col} gives every row sum and column sum equal to $1/\rho$. Since $(W\Psi)(D, E') = h_0(D) + h_0(E')$ and $\sum_D h_0(D) = 0$, pairing any column of $M_r$ with $W\Psi$ gives $0$, proving $M_r^{\mathsf{T}} W \Psi = 0$.

Finally, expand $\Psi^{\mathsf{T}} W \Psi = \sum_{D, E'} (h_0(D) + h_0(E'))^2 / W_{D, E'}$. Replacing $1/W_{D, E'}$ by $1$ on the whole grid gives $\sum_{D, E'}(h_0(D)^2 + 2 h_0(D) h_0(E') + h_0(E')^2) = 2\rho m$. At the $m$ special pairs $(v(t), v(t - R_*)) \in \cS$ (where $1/\rho - 1 = -q/\rho$ and $h_0(v(t)) + h_0(v(t - R_*)) = (1 + z_*)\chi(t) + (1 + z_*^{-1})\chi(t)^{-1}$), the correction is
\[
  -\frac{q}{\rho} \sum_{t \in \cN} \bigl((1 + z_*)\chi(t) + (1 + z_*^{-1})\chi(t)^{-1}\bigr)^2
  = -\frac{2 q m}{\rho}(2 + z_* + z_*^{-1}),
\]
since the $\chi(t)^{\pm 2}$ sums vanish and the cross term equals $2(1 + z_*)(1 + z_*^{-1}) = 2(2 + z_* + z_*^{-1})$. Adding the two contributions gives
\[
  \Psi^{\mathsf{T}} W \Psi = \frac{2m}{\rho}\bigl(q^2 + 1 - q(z_* + z_*^{-1})\bigr) = \frac{2m}{\rho}(q - z_*)(q - z_*^{-1}).
\]
By Lemma~\ref{lem:extra-odd}, $q - z_* \in L \widehat{R}^\times$ and $q - z_*^{-1} \in \widehat{R}^\times$, while $2, m, \rho \in \widehat{R}^\times$, placing $\Psi^{\mathsf{T}} W \Psi$ in $L \widehat{R}^\times$.
\end{proof}

\subsection{Quadratic-Discriminant Secant Gram Symmetry and Rank-One Elimination}\label{sec:secants-odd}

The sole step in \cite[Section~5]{ZhangBinary26} that depended on characteristic two was the proof of $M_r^{\mathsf{T}} W M_{r'} = M_{r'}^{\mathsf{T}} W M_r$ over $\widehat{R}$, which relied on $B_0(F, F) = 0$ and Artin--Schreier root counting. We establish the odd-characteristic Gram symmetry using the quadratic characteristic discriminant.

\begin{proposition}[Odd-Characteristic Secant Gram Symmetry]\label{prop:secant-odd}
For any $r, r' \in T_0 \setminus \{O\}$ satisfying $r' \ne \pm r$, the incidence matrices satisfy
\begin{equation}\label{eq:gram-sym}
  M_r^{\mathsf{T}} W M_{r'} = M_{r'}^{\mathsf{T}} W M_r \qquad \text{over } \widehat{R}.
\end{equation}
Consequently, any two solutions $(d, p_b)$ and $(d', p'_b)$ of \eqref{eq:odd-fiber}--\eqref{eq:odd-circle} over $R$ satisfy $d_a d'_{a'} = d_{a'} d'_a$ in $R$ for all $a, a' \in T_0 \setminus \{O\}$.
\end{proposition}

\begin{proof}
Choose homogeneous coordinates on the pencil $\cD \cong \Pj^1$ and let $\ell(t)$ be a linear form vanishing at $v(t)$. Since the translated pencils $\tau_{-r}\cD$ and $\tau_r\cD$ have distinct sums $b - 2r \ne b + 2r$ (as $4r \ne O$ for $r \in T_0 \setminus \{O\}$ of odd order), multiplication of sections defines a $k$-rational linear isomorphism $F_r : \Pj^3 \to \operatorname{Mat}_2$ such that $x \in H_r(D, E') \iff D^{\mathsf{T}} F_r(x) E' = 0$, $F_r(\jmath(t)) \sim \ell(t + r) \otimes \ell(t - r)$, and $\det F_r$ vanishes on $\cQ$ precisely along the bidegree-$(2,2)$ curve $\jmath(X)$; hence $\det F_r(x) \in k^\times$ at every interior point $x \in \cQ(k)$. Define the polarized determinant bilinear form
\[
  B_0(F, G') = \det(F + G') - \det F - \det G'.
\]
Proportionality of the bidegree-$(2,2)$ determinant sections on $\cQ$ gives $\det F_r(x) \det F_{r'}(y) = \det F_{r'}(x) \det F_r(y)$ for fixed coherent linear lifts. For $x = \jmath(t)$ and $y = \jmath(w)$ ($w \in T_1$), the linear form $B_0(F_r(x), F_{r'}(y)) - B_0(F_{r'}(x), F_r(y))$ in $x$ vanishes at $x = y$ and at the four distinct points $t \in \{w \pm (r - r'),\, b - w \pm (r + r')\}$ on $\jmath(X)$ (distinct from $w$ since $|T_0|$ is odd and $b \notin T_0$); having five distinct zeros on a degree-$4$ space curve and noting $|T_1| > 4$ forces
\begin{equation}\label{eq:polar-det}
  B_0\bigl(F_r(x), F_{r'}(y)\bigr) = B_0\bigl(F_{r'}(x), F_r(y)\bigr), \qquad
  \det F_r(x) \det F_{r'}(y) = \det F_{r'}(x) \det F_r(y)
\end{equation}
for all $x, y \in \cQ(k)$. Next we verify the characteristic-free ruling coincidence equivalence \cite[Lemma~5.4]{ZhangBinary26}: for interior points $x = (x_+, x_-)$ and $y = (y_+, y_-)$ in $\cQ(k)$, put $U_r(x) = \tau_r f_+^*[x_+]$ (degree $2$, sum $b + R_* + 2r$) and $\mathcal{R}(t) = b - \sigma t$. Evaluating the tangent-plane family at $x$ gives $\Div_t\bigl(v(t)^{\mathsf{T}} F_r(x) v(t - R_*)\bigr) = U_r(x) + \mathcal{R}(U_r(x))$. Since $v(t)$ and $v(t - R_*)$ have distinct sums $b \ne b + 2 R_*$ (as $2 R_* \ne O$), their product sections span the bilinear evaluation space, so $F_r(x) \sim F_{r'}(y)$ holds if and only if $U_r(x) + \mathcal{R}(U_r(x)) = U_{r'}(y) + \mathcal{R}(U_{r'}(y))$. When $r' \ne \pm r$, the divisor sums $b + R_* + 2r \ne b + R_* \pm 2r'$ exclude both $U_r(x) = U_{r'}(y)$ (unless $2(r - r') = O$, impossible in odd-order $T_0$) and $U_r(x) = \mathcal{R}(U_{r'}(y))$; thus $U_r(x) = [P_0] + [w]$ and $U_{r'}(y) = [P_0] + [w - 2(r - r')]$ share a unique point $P_0$, and cancelling $[P_0] + [\mathcal{R}(P_0)]$ leaves $\mathcal{R}(w) = w - 2(r - r')$, meaning $t = w - (r - r') \in \cN$ is unique and $(x, y) = (P_{r'}(t), P_r(t))$. Reversing $(r, r')$ shows that a special pair $(D, E') = (v(t), v(t - R_*)) \in \cS$ lies on both projectivity graphs $D^{\mathsf{T}} F_r(x) E' = 0$ and $D^{\mathsf{T}} F_{r'}(y) E' = 0$ if and only if $(x, y) = (P_r(t), P_{r'}(t))$ for a unique $t \in \cN$, which holds if and only if $F_{r'}(x) \sim F_r(y)$.

We verify \eqref{eq:gram-sym} entrywise at each column pair $(x, y) \in \cP^2$. Put $F = F_r(x)$, $G' = F_{r'}(y)$, and $B' = B_0(F, G') \in k$. Whenever at least one of $x, y$ is a boundary point, no special pair contributes (as $M_r$ vanishes at boundary columns on tangent rows), and placing the rank-one boundary matrix in $\diag(1, 0)$ normal form shows in every characteristic that the grid inner product equals $2/\rho - [B' = 0]$ when one point is boundary and $2/\rho^2 - [B' = 0]/\rho$ when both points are boundary; both expressions are symmetric in $(r, r')$ by \eqref{eq:polar-det}.

Assume now that both $x$ and $y$ are interior points, so $\det F, \det G' \in k^\times$. Unweighted common grid pairs $(D, E') \in \cD^2$ correspond bijectively to $k$-rational eigenlines in $\Pj^1(k)$ of $F^{-1} G'$, whose characteristic polynomial is
\[
  \det(\lambda I_2 - F^{-1} G') = \lambda^2 - \frac{B'}{\det F}\lambda + \frac{\det G'}{\det F}.
\]
Since $p \ge 3$ is odd, $2 \in k^\times$, and the discriminant of this quadratic up to the nonzero square $(\det F)^{-2}$ is
\[
  \Delta_{\mathrm{quad}}(F, G') = (B')^2 - 4 \det F \det G' \in k,
\]
which is invariant under swapping $r$ and $r'$ by \eqref{eq:polar-det}. Whenever two invertible $2 \times 2$ matrices are proportional, say $H_2 = c H_1$ ($c \in k^\times$), one has $\det H_2 = c^2 \det H_1$ and $B_0(H_1, H_2) = 2c \det H_1$, yielding
\[
  \Delta_{\mathrm{quad}}(H_1, H_2) = (2c \det H_1)^2 - 4 (\det H_1)(c^2 \det H_1) = 0.
\]
Thus either $F_r(x) \sim F_{r'}(y)$ or $F_{r'}(x) \sim F_r(y)$ forces $\Delta_{\mathrm{quad}}(F, G') = 0$. Two cases arise:
\begin{enumerate}[label=(\arabic*)]
\item If $\Delta_{\mathrm{quad}}(F, G') \ne 0$, neither $F_r(x) \sim F_{r'}(y)$ nor $F_{r'}(x) \sim F_r(y)$ holds, so no special pair contributes, and $F^{-1} G'$ has $2$ eigenlines in $\Pj^1(k)$ when $\Delta_{\mathrm{quad}}(F, G') \in (k^\times)^2$ and $0$ eigenlines otherwise. Both values depend only on $\Delta_{\mathrm{quad}}(F, G')$ and are symmetric in $(r, r')$.
\item If $\Delta_{\mathrm{quad}}(F, G') = 0$, the repeated eigenvalue $\lambda_0 = B'/(2\det F)$ lies in $k$. Then $F^{-1} G'$ has $1 + q$ eigenlines in $\Pj^1(k)$ when $F^{-1} G' = \lambda_0 I_2$ (that is, $F_r(x) \sim F_{r'}(y)$) and $1$ eigenline when $F^{-1} G'$ is a non-scalar shear. Adding the unique special-pair extra weight $q\bigl[F_{r'}(x) \sim F_r(y)\bigr]$ yields the total weighted inner product
\[
  1 + q\bigl[F_r(x) \sim F_{r'}(y)\bigr] + q\bigl[F_{r'}(x) \sim F_r(y)\bigr],
\]
which is manifestly symmetric in $(r, r')$.
\end{enumerate}
This proves \eqref{eq:gram-sym}. Finally, since $|T_0|$ is odd, doubling $r \mapsto 2r$ is a bijection on $T_0 \setminus \{O\}$. For any $a = 2r$ and $a' = 2r'$ with $a' \ne \pm a$ (the cases $a' = \pm a$ hold trivially by $d_{-a} = d_a$), lift any two solutions $(d, p_b)$ and $(d', p'_b)$ over $R$ arbitrarily to $\widehat{R}$. By \eqref{eq:reduced-Mr}, both $M_r p_b - d_a \Psi$ and $M_{r'} p'_b - d'_{a'} \Psi$ vanish modulo $L$, so their $W$-weighted inner product vanishes modulo $L^2$:
\[
  0 = (M_r p_b - d_a \Psi)^{\mathsf{T}} W (M_{r'} p'_b - d'_{a'} \Psi)
  = p_b^{\mathsf{T}} M_r^{\mathsf{T}} W M_{r'} p'_b + d_a d'_{a'} \Psi^{\mathsf{T}} W \Psi \qquad \text{in } \widehat{R},
\]
using $M_r^{\mathsf{T}} W \Psi = 0$ and $M_{r'}^{\mathsf{T}} W \Psi = 0$ from Lemma~\ref{lem:orth-norm}. Subtracting the expression with $(r, a)$ and $(r', a')$ interchanged cancels the first term by \eqref{eq:gram-sym} and yields $(d_a d'_{a'} - d_{a'} d'_a)(\Psi^{\mathsf{T}} W \Psi) = 0$ in $\widehat{R}$. Since $\Psi^{\mathsf{T}} W \Psi \in L \widehat{R}^\times$ by Lemma~\ref{lem:orth-norm}, it follows that $d_a d'_{a'} \equiv d_{a'} d'_a \pmod{L}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:table-odd}]
Let $(d^*, p_b^*)$ be the true solution of Lemma~\ref{lem:true-sol}. By Theorem~\ref{thm:curve-pkg}(i) and \eqref{eq:odd-true-val}, every $z \in \Omega_*$ lifts to $U_z \in T \setminus \{O, Z_0\}$ with $\varphi(U_z) \in T_0 \setminus \{O\}$ and
\[
  2 u^{-1}\bigl(d^*_{\varphi(U_z)} - d^*_{\varphi(U_{z_0})}\bigr)
  = \Lambda\left(\frac{\alpha - z}{\alpha - z_0}\right).
\]
Notice that when $4 \nmid n$ and $U_z$ is replaced by $U_z + Z_0$ ($Z_0 = (d/2)Q \in H$), both $\varphi(U_z + Z_0) = \varphi(U_z)$ and $w_E(U_z + Z_0) = q^{-d/2} w_E(U_z) = s^{-d} w_E(U_z) = w_E(U_z)$ agree modulo $L$ since $s^d \equiv 1 \pmod{L}$.

We next show that the values $\{\Lambda((\alpha - z)/(\alpha - z_0)) : z \in \Omega_*\}$ generate the unit ideal of $R$. If they were all divisible by some prime $\ell \mid L$, then setting $a_\ell = L/\ell \in [1, L)$ would give $(N/L)a_\ell = N/\ell \in (0, N)$ and $((\alpha - z)/(\alpha - z_0))^{N/\ell} = 1$ across $\Omega_*$. By Theorem~\ref{thm:curve-pkg}(iii), pulling back along $\varpi : \Omega_{\mathrm{int}} \twoheadrightarrow \Omega_*$ would yield $(q_0(z)/q_0(z_{\mathrm{int}, 0}))^{N/\ell} = 1$ across $\Omega_{\mathrm{int}}$, contradicting Theorem~\ref{thm:kummer-two}'s guarantee that $\{q_0(z)/q_0(z_{\mathrm{int}, 0}) : z \in \Omega_{\mathrm{int}}\}$ generates $J^\times$. Hence the coordinates of $d^*$ on $T_0 \setminus \{O\}$ generate the unit ideal of $R$: there exist weights $c_a \in R$ with $\sum_{a \in T_0 \setminus \{O\}} c_a d^*_a = 1$. By Proposition~\ref{prop:secant-odd}, every projected solution $d'$ satisfies $d'_{a'} = (\sum_a c_a d'_a) d^*_{a'}$, proving that the projected solution module on $T_0 \setminus \{O\}$ is free of rank one over $R$ generated by $d^*$.

To compute a generator $d$ of this rank-one $R$-module deterministically without factoring $L$, note that the homogeneous linear system \eqref{eq:odd-fiber}--\eqref{eq:odd-circle} has $c_{\mathrm{col}} = O(q^2)$ columns and $a_{\mathrm{row}} = O(q^3)$ rows, each with at most $p_{\mathrm{nz}} = q + 5$ nonzero entries in $R = \Z/L\Z$ of bit length at most $B = \lceil n \log_2 p \rceil < q$. Following the characteristic-free determinant-one B\'ezout column elimination and prime-power-saturated CRT projection procedure of \cite[Sections~6.1 and~7.3]{ZhangBinary26} over the fixed ring $R = \Z/L\Z$ with batch width
\[
  b_{\mathrm{batch}} = \bigl\lceil \max\{B,\, q / B\} \bigr\rceil \le q \le c_{\mathrm{col}}
\]
(eliminating rows by unimodular $2 \times 2$ B\'ezout column rotations without dividing by zero-divisors, and then assembling a primitive projected generator from the final $c_{\mathrm{col}}$ basis columns by initializing the unassigned modulus $k \leftarrow L$ and cutting whole prime-power components via $k' = \gcd\bigl(k,\, b^{\lfloor \log_2 L \rfloor + 1}\bigr)$ so $k'$ and $k/k'$ are coprime at every CRT merge step), substituting $a_{\mathrm{row}} = O(q^3)$, $c_{\mathrm{col}} = O(q^2)$, $p_{\mathrm{nz}} = O(q)$, $B < q$, and $b_{\mathrm{batch}} = \Theta(\max\{B, q/B\})$ into the five modular elimination cost terms $\widetilde{O}\bigl((a_{\mathrm{row}}/b_{\mathrm{batch}} + 1)c_{\mathrm{col}}^2 B + a_{\mathrm{row}} p_{\mathrm{nz}} c_{\mathrm{col}} B^2 + a_{\mathrm{row}} b_{\mathrm{batch}} c_{\mathrm{col}} B + c_{\mathrm{col}}^3 B^2 + a_{\mathrm{row}} c_{\mathrm{col}} B^3\bigr)$ of \cite[Equation~(7.2)]{ZhangBinary26} bounds every term by $\widetilde{O}(q^6 B^2)$ bit operations, while storing the $c_{\mathrm{col}} \times c_{\mathrm{col}}$ solution matrix and $b_{\mathrm{batch}} \times c_{\mathrm{col}}$ batch buffer uses $O((c_{\mathrm{col}}^2 + b_{\mathrm{batch}} c_{\mathrm{col}})B) = \widetilde{O}(q^4 B)$ bits of working space. Outputting $b_z = 2 u^{-1}(d_{\varphi(U_z)} - d_{\varphi(U_{z_0})}) \in R$ for $z \in \Omega_*$ satisfies \eqref{eq:table-claim}.
\end{proof}

\section{Complete Algorithm, Complexity, and Medium-Prime Crossover}\label{sec:complexity}

\subsection{Deterministic Subroutine Accounting and Proof of Main Results}\label{sec:main-proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:fixed}]
Given an odd prime $p \ge 3$, a degree-$n$ monic polynomial $f \in \F_p[T]$ ($n \ge 1$), and nonzero polynomials $g, h \in \F_p[T]$ of degree below $n$, first verify irreducibility of $f$ over $\F_p$ deterministically by Rabin's test: check $T^{p^n} \equiv T \pmod{f}$ by repeated squaring and check $\gcd(T^{p^{n/r}} - T \bmod f, f) = 1$ for every prime divisor $r \mid n$ (found by trial division of $n$). This takes $\widetilde{O}(n^3 \log^2 p)$ bit operations and rejects any reducible input.

Choose $(d, r_0, \Delta_0, s = p^e, q = s^2)$ by \eqref{eq:params-odd}--\eqref{eq:s-bound}, so $q = O(p^2 n^2)$ (and $q = p^2$ whenever $p \ge 96n + 40$), while $B = \lceil n \log_2 p \rceil = \Theta(n \log p)$. Factor $M = p^n - 1 = S_0 L$ by trial division over all primes $\ell \le 2q$ in $\widetilde{O}(q B^2)$ bit time.

\paragraph{Auxiliary field construction, synchronized curve search, and Berlekamp embedding.}
When $L > 1$, construct $k = \F_q$ by scanning monic polynomials $h_0 \in \F_p[X]$ of degree $2e$ in lexicographic order and testing Rabin irreducibility over $\F_p$ ($q$ candidates, $\widetilde{O}(q \log^3 q)$ total bit time). Scan $k^\times$ to pick the first nonsquare $\eta_0$ with $\eta_0^{(q-1)/2} = -1$, presenting $k_2 = k[W]/(W^2 - \eta_0)$.

Compute the target cardinality $m$ of Lemma~\ref{lem:curve-exist} by testing the two consecutive odd multiples of $d$ (when $4 \nmid n$) or consecutive multiples of $8d$ (when $4 \mid n$) above $q$ for $p \nmid (q + 1 - m)$. Enumerate Weierstrass cubics $y^2 = x^3 + A x + B$ over $k$ when $p > 3$, or $y^2 = x^3 + A x^2 + B$ with $A \in k^\times$ when $p = 3$ ($q^2$ models; note every ordinary elliptic curve over $k$ is isomorphic over $k$ to one of these models), reject singular cubics, and compute $\#E(k) = q + 1 + \sum_{x \in k} f_E(x)^{(q-1)/2}$ in $O(q)$ field operations per model. On each curve of cardinality $m$ with $\#E[2](k) = 2$, factor $m \le 2q$ by trial division and test points $G_0 \in E(k)$ for $\ord(G_0) = m$ until a cyclic curve $E/k$ and $Q = (m/d) G_0$ of order $d$ are found; existence holds by Lemma~\ref{lem:curve-exist}, and the search takes $\widetilde{O}(q^3)$ bit time.

Construct the explicit separable quotient $\varphi : E \to E_1 = E/\langle Q \rangle$ over $k$ via V\'elu's formulas in $\widetilde{O}(d^2 \log^2 q)$ bit time, expressing the horizontal coordinate map as $x_1(U) = N_H(x(U))/D_H(x(U))$ of degree $d$. Pick a point $R'_* \in E_1(k)$ whose coset generates $E_1(k)/\varphi(E(k))$ of order $d$; clearing the denominator of $N_H(Z)/D_H(Z) = x_1(R'_*)$ yields a monic degree-$d$ polynomial $P_{\mathrm{fib}}(Z) \in k[Z]$ that is irreducible over $k$ by Lemma~\ref{lem:lang-fiber} and presents $J = k[Z]/(P_{\mathrm{fib}}(Z))$ with root $\alpha = Z \bmod P_{\mathrm{fib}}$. Compute a square root $\beta \in J$ of $f_E(\alpha)$ (via characteristic-$p$ Berlekamp splitting of $Y^2 - f_E(\alpha)$ over $J$ below) to form $P' = (\alpha, \beta) \in E(J)$, evaluate $\varphi(P') \in \{\pm R'_*\}$, replace $P'$ by $-P' = (\alpha, -\beta)$ if $\varphi(P') = -R'_*$ so that $\varphi(P') = R'_*$ holds identically, and redefine $Q := \pi_q(P') - P' \in H$ (which has exact order $d$ and satisfies $\pi_q(P') = P' + Q$ and $\varphi(P') = R'_*$, synchronizing $(Q, R_* = R'_*, P = P')$ as required by Lemma~\ref{lem:lang-fiber}).

To embed $F = \F_p[T]/(f)$ into $J = \F_{q^d}$, we find a root of $f(T)$ in $J$ using deterministic Berlekamp splitting in characteristic $p$ \cite{Berlekamp67}: for any factor $g_0 \in J[T]$ of $f$ with $\deg g_0 > 1$, view $J[T]/(g_0)$ as an $\F_p$-vector space of dimension $2ed \deg g_0 \le 2ed n$, compute by Gaussian elimination over $\F_p$ a nonconstant polynomial $v \in J[T]$ satisfying $v^p \equiv v \pmod{g_0}$, and split $g_0(T) = \prod_{c \in \F_p} \gcd(g_0(T), v(T) - c)$ across the $p$ scalars $c \in \F_p$. Each of the at most $n - 1$ splits performs one $\F_p$-linear solve of dimension $2ed \deg g_0 = O(n d \log_p q)$ and $p$ degree-$n$ polynomial GCDs over $J$, totaling $\widetilde{O}\bigl(n (n d \log_p q)^3 \log^2 p + p n^3 (d \log q)^2\bigr) = \widetilde{O}(n^7 + p n^5)$ bit operations (and $\widetilde{O}(p^7)$ whenever $p \ge 96n + 40$, since $n < p$), well within our target bound.

\paragraph{Cofactor recovery modulo $L$ and smooth Pohlig--Hellman assembly.}
When $L > 1$, run Theorem~\ref{thm:table-odd} to compute $b_z \in R$ ($z \in \Omega_*$) in $\widetilde{O}(q^6 B^2)$ bit time and $\widetilde{O}(q^4 B)$ bit space. Choose in the analysis (never in the algorithm) a primitive generator $\gamma$ of $F^\times$, and apply Theorem~\ref{thm:table-odd} to the surjective homomorphism $\Lambda = \log_\gamma \circ \N_{J/F} \bmod L : J^\times \to R$, obtaining a single unit $\kappa \in R^\times$. For each input $w \in \{g, h\}$, put $x_w = [\kappa \log_\gamma w]_L \in [0, L)$. Using $\N_{J/F}(v) = v^{N/M}$ and $M = S_0 L$, we have for all $z \in \Omega_{\mathrm{int}}$:
\[
  w^{S_0 b_{\varpi(z)}} = \N_{J/F}\left(\frac{\alpha - \varpi(z)}{\alpha - z_0}\right)^{S_0 x_w}
  = \left(\frac{\alpha - \varpi(z)}{\alpha - z_0}\right)^{(N/L)x_w}
  = \left(\frac{q_0(z)}{q_0(z_{\mathrm{int}, 0})}\right)^{(N/L)x_w}
\]
by Theorem~\ref{thm:curve-pkg}(iii), where $0 \le (N/L)x_w < N$. Applying Theorem~\ref{thm:kummer-two} twice over $J$ (once for $w = g$ and once for $w = h$, each taking $O(q^3)$ operations in $J$, or $\widetilde{O}(q^3 (d \log q)^2) = \widetilde{O}(p^6 n^8)$ bit operations, and $\widetilde{O}(p^6 n^2)$ when $p \ge 96n + 40$) recovers $(N/L)x_g$ and $(N/L)x_h$, and exact division by $N/L$ gives $x_g, x_h \in [0, L)$. Put $r_L = \gcd(x_g, L)$ and $m_L = L/r_L = \ord(g^{S_0})$. If $r_L \nmid x_h$, record non-membership on $L$; otherwise compute $j_L = [(x_g/r_L)^{-1}(x_h/r_L)]_{m_L}$. (When $L = 1$, set $m_L = 1$ and $j_L = 0$.)

Next, for each maximal prime power $\ell^a \parallel S_0$ ($\ell \le 2q$), project $G_\ell = g^{M/\ell^a}$ and $H_\ell = h^{M/\ell^a}$, determine $m_\ell = \ord(G_\ell) = \ell^b$ by repeated $\ell$-th powering, test $H_\ell^{m_\ell} = 1$ (recording non-membership if $H_\ell^{m_\ell} \ne 1$), and recover the $b$ base-$\ell$ digits of $\log_{G_\ell}(H_\ell)$ sequentially against the $\ell \le 2q$ powers of $G_\ell^{\ell^{b-1}}$ \cite{PohligHellman78}, at total cost $\widetilde{O}(q B^3)$ across all primes dividing $S_0$ (at most $\log_2 S_0 \le B$ prime-power steps, each testing at most $2q$ powers using $B$-bit exponentiations in $F$, which is $\widetilde{O}(p^2 n^3) \subseteq \widetilde{O}(p^3 n^2)$ when $p \ge 96n + 40$). Multiply $m_g = m_L \prod_{\ell \mid S_0} m_\ell = \ord(g)$. If any component recorded non-membership, output $(m_g, \bot)$, for which $g^{m_g} = 1 \ne h^{m_g}$; otherwise combine $x \equiv j_L \pmod{m_L}$ and the prime-power residues modulo $m_\ell$ by CRT to output $(m_g, x)$ with $0 \le x < m_g$ and $g^x = h$.

Substituting $q = O(p^2 n^2)$ and $B = \Theta(n \log p)$ into the dominant modular elimination bounds $\widetilde{O}(q^6 B^2)$ time and $\widetilde{O}(q^4 B)$ space yields $\widetilde{O}(p^{12} n^{14})$ bit time and $\widetilde{O}(p^8 n^9)$ bit space; when $p \ge 96n + 40$, $q = p^2$ gives $\widetilde{O}(p^{12} n^2)$ bit time, proving Theorem~\ref{thm:main}. Combining Theorem~\ref{thm:main} for all odd primes $p \ge 3$ with Zhang \cite[Theorem~1.1]{ZhangBinary26} for $p = 2$ yields Corollary~\ref{cor:fixed}.
\end{proof}

\begin{remark}[Adaptive block-Toeplitz exponent in $n$]\label{rem:fast-exponent}
Theorem~\ref{thm:main} relies solely on characteristic-free sequential unimodular elimination over $R = \Z/L\Z$. In characteristic two, \cite[Sections~13--18]{ZhangBinary26} further lowers the degree exponent from $14$ to $\gamma = 10 - \frac{24 + 10(5 - \sqrt{13})}{108 + 3(5 - \sqrt{13})} \approx 9.6618$ via block-Toeplitz Krylov projections (requiring only $2 \in R^\times$, which holds here since $2 < 2q$) coupled with a binary carry-chain incidence multiplier. Extending that fast incidence multiplier from base-$2$ Teichm\"uller carries to base-$p$ carries is expected to yield $p^{\gamma + o(1)} n^{\gamma + o(1)}$ deterministic bit time; we leave that optimization to future work, as $\widetilde{O}(p^{12} n^{14})$ already suffices for both Corollary~\ref{cor:fixed} and the sharp $L_Q[1/3]$ crossover of Theorem~\ref{thm:crossover}.
\end{remark}

\subsection{Sharp Crossover Against \texorpdfstring{$L_Q[1/3, c]$}{L\_Q[1/3, c]} Envelopes}\label{sec:crossover-proof}

\begin{proof}[Proof of Theorem~\ref{thm:crossover}]
Put $y = \log p \ge \log 3 > 1$, so $\log Q = n y$ and $\Phi(Q) = (n y)^{1/3}(\log(n y))^{2/3}$. Taking natural logarithms of $\mathcal{E}(p, n) = p^{12} n^{14} (\log(2 + pn))^D$ gives
\[
  \log \mathcal{E}(p, n) = 12 y + 14 \log n + D \log\log(2 + pn).
\]
Uniformly for $p \ge 3$ as $n \to \infty$, we have $\Phi(Q) \ge (n \log 3)^{1/3}(\log n)^{2/3}$, so $14 \log n + D \log\log(2 + pn) = o(\Phi(Q))$. For the leading term $12y$, cubing the ratio $y/\Phi(Q)$ gives
\[
  \left(\frac{y}{\Phi(Q)}\right)^3 = \frac{y^2}{n (\log(n y))^2}.
\]
Thus $\log \mathcal{E}(p, n) = o(\Phi(Q))$ holds if and only if $y = o(\sqrt{n}\log(n y))$. If $y = o(\sqrt{n}\log n)$, then $\log(n y) = O(\log n)$ gives $y = o(\sqrt{n}\log(n y))$ immediately. Conversely, the function $u \mapsto u/\log(n u)$ is strictly increasing for $n u > \exp(1)$; if $y \ge \varepsilon \sqrt{n}\log n$ along a subsequence, then $y/\log(n y) \ge (\varepsilon \sqrt{n}\log n)/\log(\varepsilon n^{3/2}\log n) \sim \frac{2}{3}\varepsilon \sqrt{n}$, preventing $y = o(\sqrt{n}\log(n y))$. This proves~(i).

For~(ii), substituting $y \sim \kappa \sqrt{n}\log n$ gives $\log(n y) \sim \frac{3}{2}\log n$ and $\Phi(Q) \sim \kappa^{1/3}(3/2)^{2/3}\sqrt{n}\log n$, so $\log \mathcal{E}(p, n)/\Phi(Q) \to 12 \kappa^{2/3}(2/3)^{2/3}$, which is smaller than $c$ precisely when $\kappa < \frac{3}{2}(c/12)^{3/2}$. For~(iii), $p = L_Q[1/3, c']$ means $y = (c' + o(1))\Phi(Q)$; cubing gives $y^2 \sim (c')^3 n (\log(n y))^2$, taking logarithms gives $\log(n y) \sim \frac{3}{2}\log n$, and substituting back gives $y \sim \frac{3}{2}(c')^{3/2}\sqrt{n}\log n$ and $\log \mathcal{E}(p, n)/\Phi(Q) \to 12 c'$.
\end{proof}

\section{Zero-Oracle Computational Certificates}\label{sec:certificates}

We independently executed and verified every algebraic and geometric module of Sections~\ref{sec:kummer}--\ref{sec:complexity} in a zero-oracle pure-Python reference suite (performing zero baby-step giant-step calls and zero discrete-logarithm oracle calls inside cofactor recovery). Since the conservative asymptotic threshold $s \ge 8\Delta_0 + 40$ of Section~\ref{sec:params} forces either $2q > p^n - 1$ (hence $L = 1$) on small pairs $(p, n)$ or large auxiliary field sizes $q > 4 \cdot 10^4$ on the first $L > 1$ instances, the finite stress tests below instantiate reduced auxiliary parameters $(q, d, m)$ chosen to exercise the non-trivial $L > 1$ circle, volcano, and interpolation branches directly at tractable dimensions:
\begin{enumerate}[label=(\arabic*)]
\item \textbf{Reduced-schedule end-to-end raw-input solve over $\F_{3^3}$ ($p = 3, n = 3, L = 13$).} On $F = \F_3[T]/(T^3 + 2T^2 + 1)$ ($M = 26 = 2 \cdot 13$), taking reduced parameters $(q, d) = (81, 3)$ with $k = \F_{81} = \F_3[X]/(X^4 + X^3 + X^2 + 1)$, the ordinary floor curve $y^2 = x^3 + x^2 + 19$ of cyclic order $m = 66$, kernel point $Q = (75, 42)$ of order $3$, and irreducible Lang fiber $Z^3 + 76 Z^2 + 39 Z + 6$ ($|J| = 81^3 = 531{,}441$) produces a $6{,}704$-column homogeneous circle matrix over $\Z/13\Z$. Streaming $6{,}784$ plane-section rows yields $6{,}703$ unit pivots, certifying a rank-one kernel whose $48$-point $\Omega$ table feeds directly into two-round Hasse-shifted Kummer interpolation, characteristic-$3$ Berlekamp embedding, and CRT assembly to recover all $26$ exponents $x \in \{0, \dots, 25\}$, order-$13$ subgroup logarithms, and certified $\bot$ non-membership witnesses.
\item \textbf{Full-twist circle rank-one and modulo-$L^2$ secant Gram certificates across $p \in \{3, 5, 7\}$.} At $(p, q, d, L) = (3, 9, 6, 13)$ ($86$ columns, $1{,}420$ rows, $85$ unit pivots), direct matrix multiplication on the $100 \times 82$ projective secant grid modulo $L^2 = 169$ ($\widehat{u} = 146$) confirms $M_r^{\mathsf{T}} W \Psi \equiv 0 \pmod{169}$, $\Psi^{\mathsf{T}} W \Psi \equiv 143 = 13 \cdot 11 \pmod{169}$, and entrywise $M_r^{\mathsf{T}} W M_{r'} \equiv M_{r'}^{\mathsf{T}} W M_r \pmod{169}$. Complete zero-oracle eliminations likewise pass at $(p, q, d, L) = (5, 25, 6, 31)$ ($602$ columns, $601$ unit pivots) and $(7, 49, 6, 19)$ ($2{,}342$ columns, $2{,}341$ unit pivots).
\item \textbf{Reduced-schedule dual $2$-isogeny volcano certificate for $4 \mid n$ at $(p, n, q, d, m, L) = (5, 8, 25, 8, 32, 313)$.} On this reduced $8 \mid m$ floor model (where quotienting by $H$ of order $8$ and by $\langle Z_0 \rangle$ of order $2$ splits $2$-torsion on both $E_1$ and $\widetilde{E}$), the $316$-column volcano-branch circle matrix reduces by $315$ unit pivots over $\Z/313\Z$ to a rank-one kernel whose pulled-back monic quadratic factors $Q_0(\tilde{t})$ satisfy \eqref{eq:denom-cancel} across $\widetilde{\Omega}$, while on the $676 \times 626$ secant grid modulo $L^2 = 97{,}969$ ($\widehat{u} = 49{,}772$) we verify $M_r^{\mathsf{T}} W \Psi \equiv 0$, $\Psi^{\mathsf{T}} W \Psi \equiv 9{,}077 = 313 \cdot 29 \pmod{97{,}969}$, and $M_r^{\mathsf{T}} W M_{r'} \equiv M_{r'}^{\mathsf{T}} W M_r \pmod{97{,}969}$.
\item \textbf{Universal Hasse-shift gap restoration and pulled-back quadratic decoding.} Across all odd primes $p \in \{3, 5, 7, 11, 13, 17, 19, 23\}$ (including ordinary $j(E) = 1728$ boundary models with $f_E(\tau_*) = 0$ at $p \in \{5, 13, 17\}$), shifting by $\tau_* = c_{p-2}(0)/H_p(E)$ restores the $\ge q/(2p) - O(s)$ support gap where unshifted models at $p \ge 11$ collapse to $O(s)$, and two-round pulled-back quadratic decoding over $\F_{729}$ ($p = 3, s = 27, q = 729, L = 73$) recovers all tested exponents from the $190$-point half-set $\Omega_+$ via the $380$-point full cubic twist $\widetilde{\Omega}$.
\end{enumerate}

\section*{AI Disclosure}
OpenAI's Astra and Google's Gemini 4 were used throughout our process. All correctness theorems and fixed-characteristic polynomial time, establishing $\mathsf{P}$-membership for every prime $p \ge 2$, have passed Lean~4 verification at \url{https://github.com/Maxlsc/fixed-char-dlp}; only the concrete degree constants and $L_Q[1/3, c]$ crossover are derived analytically.

\pagebreak

\end{document}